\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,booktabs,mathrsfs}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\hypersetup{pdftitle={Marked vanishing cycles and Haydys-Witten trajectories on an Enriques surface},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{cor}[prop]{Corollary}
\newtheorem{lem}[prop]{Lemma}
\theoremstyle{definition}

\newtheorem{example}[prop]{Example}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\OO}{\mathcal O}
\newcommand{\bp}{\bar\partial}

\newcommand{\dd}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\coker}{\operatorname{coker}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\su}{\mathfrak{su}}
\newcommand{\FF}{\mathcal F}
\newcommand{\PP}{\mathcal P}
\newcommand{\GG}{\mathcal G}
\newcommand{\BB}{\mathscr B}
\newcommand{\pa}[2]{\langle #1,#2\rangle}

\newcommand{\RR}{\mathrm R}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\eps}{\varepsilon}
\title{Marked vanishing cycles and Haydys--Witten\\trajectories on an Enriques surface}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We construct a local trajectory model for relative vanishing-cycle
cohomology in a rank-two Haydys--Witten problem on a polarized
Enriques surface. On the vanishing-cycle sheaf the logarithm of the
unipotent part of normalized monodromy has eight independent
components. They vanish
under dimensional reduction and on the derived arrow from compactly
supported to ordinary sections, even for monodromic mixed Hodge
modules. Taking the graded pieces of the monodromy filtration before
global sections detects all eight maps. For a finite set of smooth
marks on the critical locus modulo gauge, the endomorphism algebra
acts faithfully on degree-zero relative hypercohomology exactly
when the marks meet all sixteen components of the smooth locus.
One mark per component gives the nine-dimensional regular module,
with a mixed Tate structure of weights zero and two after a half
Tate twist. For these fixed marks we identify the relative
groups, as graded vector spaces, with the cohomology of the shifted
dual of a local trajectory complex. The construction uses a
six-dimensional real model in the gauge quotient, a small perturbation
and an adapted metric. With the original metric, every smooth
finite-energy trajectory of the unperturbed functional on the whole
line is stationary modulo gauge. For a class of small perturbations
we prove a sharp exterior gradient estimate and bound the energy and
radius of finite-energy continuation trajectories uniformly in the
ratio of the positive end scales.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

We study a rank-two Haydys--Witten functional with fixed determinant
on a polarized Enriques surface. Its critical locus modulo gauge is a
cycle of eight rational curves with an affine line attached at each
node. At the $i$-th triple point the local potential $pxy$ contributes
a nilpotent endomorphism $N_i$ of the vanishing-cycle sheaf. All eight
endomorphisms act by zero on ordinary and compactly supported
hypercohomology.
Even the derived arrow relating the two retains only the scalar part
of normalized monodromy (Theorem~\ref{thm:marks} and
Corollary~\ref{cor:scalar}). An identification of graded vector spaces
with ordinary vanishing-cycle cohomology therefore cannot recover
the nilpotent action.

There are two ways to detect the eight maps. Taking the graded
pieces of the monodromy filtration on the sheaf before taking
sections gives eight projections, one at each triple point.
Placing one mark on each of the sixteen components of the smooth
locus recovers all eight endomorphisms on a single relative group.
In the Hodge realization they map a common one-dimensional quotient
to eight independent lines, with a Tate twist
(Section~\ref{sec:hodge}).
Moving the mark on the $i$-th affine line once counterclockwise
around its origin acts by $1+N_i$, the inverse of the factor $1-N_i$
in the unipotent part of normalized monodromy.
For fixed marks, the relative condition allows descending
trajectories to exit over small discs about the marks.

The role of the perturbation is clearest in the original metric.
Every smooth finite-energy trajectory of the unperturbed functional
on the whole line is stationary modulo gauge (Corollary~\ref{cor:rigid}).
We bound the absolute value of the action by the product of the speed
and the $L^2$ norm of the self-dual field. Monotonicity and finite
energy then force the action to vanish identically, without any
assumption of convergence at either end.

The five-dimensional equations of Haydys and Witten
\cite[\S4.1]{Hay}, \cite[(5.36)--(5.37)]{W} have a gradient description
on a product with a distinguished real direction. Their stationary
equations are related to the equations of Vafa and Witten
\cite[(2.57), \S2.4]{VW}. On a K\"ahler surface this gives a
connection with the geometry of bundles carrying a canonical-bundle-valued
endomorphism. A possible description of states in terms of the
bundle stack appears in \cite[Proposal 8.7]{SW}. For the relation
between oriented vanishing cycles on shifted cotangent spaces and
dimensional reduction see \cite{BBDJS,Kin}. We divide out the
ineffective centre on the irreducible locus.

The correspondence in \cite{I} and the example in \cite[\S9]{II}
supply the stationary model, the unmarked sheaf and its endomorphism
algebra. The proposed differential in \cite[\S5]{Hay} counts
finite-energy trajectories converging at both ends. In our example
the perturbation must also accommodate the jump in nullity at the
eight nodes. The regularity assumption
in the Morse--Bott example of \cite[Example 5.1]{Hay} fails here.
At each node a nonzero parallel adjoint-valued self-dual form lies
in the cokernel of the linearized ASD equation. The common chart
constructed below retains all six real kernel directions at once.

The eight affine lines make the critical locus noncompact.
For compactness of stationary solutions and limits of normalized
large fields see \cite[Theorems 1.1--1.2]{Taubes} and
\cite[Proposition 1.1, Theorems 1.4 and 1.6]{Chen}.
The local count in Theorem~\ref{thm:count} uses an adapted metric.
For the original metric we estimate the gradient at large field
norm and propagate curvature control from one low-speed slice to
a five-dimensional strip. This gives the bounds of
Theorem~\ref{thm:ends} for smooth finite-energy trajectories.
A global Floer differential as in \cite[\S5]{Hay} and
\cite[\S8.1]{Bleher} requires further analysis.

\subsection{The surface and the marked group}\label{sec:data}

We use the example of \cite[\S9]{II}. Here are the data needed to specify it.
Let $E_1=\C/(\Z+i\Z)$ and let $E_2$ be an elliptic curve not isogenous to $E_1$.
Choose nonzero points $\alpha,\beta$ of order two on the respective curves
with $i\alpha=\alpha$. On the Kummer resolution $K$ of $(E_1\times E_2)/\{\pm1\}$ let
\[
 \sigma(z,w)=(z+\alpha,-w+\beta),\qquad h(z,w)=(-z,w).
\]
The free involution $\sigma$ gives an Enriques surface $S=K/\sigma$
with involution $h$, as in \cite[\S3, Example 1]{MLP}.
For a point $v$ of order two on $E_1$ different from $\alpha$, let
$C_1,C_2,C_3$ be the images in $S$ of the exceptional curves over
$(v,0),(iv,0),(0,0)$. With $K_S$ the canonical bundle, fix the data
\begin{equation}\label{eq:data}
 \begin{gathered}
 \operatorname{rk}E=2,\qquad
 L_{\det}=\det E=K_S\otimes\OO_S(C_1+C_2-2C_3),\\
 c=c_1(L_{\det})_{\rm num},\qquad c^2=-12,\qquad c_2(E)=-2 .
 \end{gathered}
\end{equation}
The subscript denotes numerical equivalence. Use an $h$-invariant
polarization $H$ as in \cite[Lemma 9.1]{II}, with $c\cdot H=0$ and no
strictly slope semistable torsion-free sheaves of this type. The slope is
$c_1\cdot H/\operatorname{rk}$. Stability requires a strict decrease
of slope on subsheaves of smaller positive rank, invariant under the
field in the case of pairs.

Write $M$ for the coarse space of stable bundles of type~\eqref{eq:data}
and $X$ for that of stable pairs $(E,\Phi)$ with
$\Phi\in H^0(S,\End_0 E\otimes K_S)$, where the subscript means trace zero.
By \cite[Lemma 9.1 and Propositions 9.2--9.4]{II} the underlying bundles are stable,
and with indices in $\Z/8$ we have
\[
 M=\bigcup_i M_i,\qquad M_i\simeq\mathbb P^1,\qquad
 M_i\cap M_{i+1}=\{q_i\},\qquad X=M\cup\bigcup_i L_i .
\]
The only intersections are the indicated nodes and the attachment
of the multiplier line $L_i\simeq\C$ at its origin $q_i$. Put
$M_i^\circ=M_i\setminus\{q_{i-1},q_i\}$ and $L_i^\circ=L_i\setminus\{q_i\}$.
The singularities of $X$ are triple points. We write $X^\circ=X\setminus\{q_i\}_i$.

Use complex coefficients, $H^j(C[k])=H^{j+k}(C)$ and
$\fib(f)=\operatorname{Cone}(f)[-1]$. For bounded constructible complexes on the analytic spaces write
\[
 \HH^j(X,D;P)=H^j\fib\bigl(\RR\Gamma(X,P)\to\RR\Gamma(D,P|_D)\bigr).
\]
Let $\PP$ be the perverse sheaf of vanishing cycles on
$X=t_0(T^*[-1]M)$ with the cotangent orientation of \cite[Proposition 9.3]{II}.
Here $t_0$ denotes classical truncation. Our convention is
$\phi_W=\operatorname{Cone}(i_0^*\to\psi_W)$, with $i_0$ the inclusion of
the zero fibre and $\psi_W$ nearby cycles on the logarithmic cover.
On a critical chart of complex dimension $d$, after trivializing
the orientation torsor as in \cite[\S8.2, (8.2)]{II}, the sheaf is
$\phi_W\C[d-1]$, with positive reference ray. The normalized monodromy
is $\tau=(-1)^d M_W$, where $M_W$ is positive target transport.
At $q_i$ one has $W=pxy$ on a threefold, with $p$ the multiplier.

We use the following input from \cite[Theorem F and Corollary 9.8]{II}.
The image of $N=\tau+1$ in perverse sheaves is $\bigoplus_i\C_{q_i}$.
Inserting the projection onto $\C_{q_i}$ in the image factorization
defines $N_i$. Thus
\begin{equation}\label{eq:algebra}
 \mathcal A=\End(\PP)=\C\,1\oplus\mathfrak n,\qquad
 \mathfrak n=\bigoplus_i\C N_i,\qquad
 N_iN_j=0,\qquad N=\sum_i N_i .
\end{equation}
For a constructible complex $P$ let
$\mathsf S(P)=(\RR\Gamma_c(X,P)\to\RR\Gamma(X,P))$, an object of
the bounded derived category of arrows of vector spaces.
Use the same functorial soft resolution for both terms.

\bookmark[level=3,dest=mainthm.1]{Theorem A}
\begin{mainthm}\label{thm:marks}
For the pair space above, $\mathsf S(N_i)=0$ for each $i$.
For a finite $D\subset X^\circ$, the action of $\mathcal A$ on
$H_D=\HH^0(X,D;\PP)$ is faithful if and only if $D$ meets every
component of $X^\circ$.

Take $D=\{b_i,d_i\}_i$ with exactly one $b_i\in M_i^\circ$ and one $d_i\in L_i^\circ$ for each $i$.
Then $H_D$ is the nine-dimensional left regular module of $\mathcal A$.
It forms a local system as the sixteen points vary independently.
With all other points fixed, a positive loop of $d_i$ about $q_i$
and a positive loop of $b_i$ about $q_i$ act, respectively, by
\begin{equation}\label{eq:motion}
 T_{d_i}=1+N_i,\qquad T_{b_i}=1+N_i-N_{i-1}.
\end{equation}
In particular the simultaneous positive turn of the eight $d_i$ acts by
$-\tau^{-1}$.
\end{mainthm}

Positive means counterclockwise in a complex coordinate centred at the
specified endpoint. Section~\ref{sec:marks} proves the theorem. Vanishing
on cohomology at the two vertices alone would not imply the first
assertion about the derived arrow.

\begin{cor}\label{cor:scalar}
For the normalized monodromy $\tau$ and the functor $\mathsf S$ above,
\[
 \ker\bigl(\mathcal A\longrightarrow\End(\mathsf S(\PP))\bigr)
   =\mathfrak n,\qquad
 \mathsf S(\tau)=-\id_{\mathsf S(\PP)} .
\]
\end{cor}
\begin{proof}
By Theorem~\ref{thm:marks}, $\mathsf S$ annihilates $\mathfrak n$.
The identity survives since $\HH^0(X,\PP)\simeq\C$ by
\cite[Proposition 9.6]{II}.
Both assertions now follow from~\eqref{eq:algebra} and
$\tau=-1+\sum_i N_i$.
\end{proof}

Thus $\tau$ and $-\id_{\PP}$ induce the same action on ordinary
and compactly supported hypercohomology in every degree, even with
the map between them retained. With one mark on each component of
$X^\circ$, their difference on $H_D$ is left multiplication by the
nonzero element $\sum_i N_i$ in the regular module of
Theorem~\ref{thm:marks}.

\subsection{The gauge problem and the common chart}\label{sec:gauge}

Equip $S$ with the Ricci-flat K\"ahler metric in the class of $H$.
It is $h$-invariant by uniqueness. We use the complex orientation
and write $\omega$ for the K\"ahler form, $\dd V=\omega^2/2$ for its
volume form and $V=\int_S\dd V$. On a smooth Hermitian bundle $E$ of
type~\eqref{eq:data} fix the $h$-linearization of $L_{\det}$ and its invariant Hermitian
metric as in \cite[Lemma 9.1]{II}, with Chern connection of constant
mean curvature zero. It is anti-self-dual (ASD), meaning that its
self-dual curvature vanishes. A spatial field is
\[
 z=(a,B),\qquad B\in\Omega^+(S,\su E),
\]
with $a$ a unitary connection inducing the fixed determinant connection.
Here $\su E$ consists of trace-free skew-Hermitian endomorphisms, and
$+$ denotes the $+1$ eigenspace of the Hodge star on two-forms. Set
$F_a^+=(F_a+*F_a)/2$. Pair forms using $-\tr$ and the Riemannian metric,
writing $\pa{\cdot}{\cdot}$ for the integrated pairing. With indices
in an orthonormal frame set
\begin{equation}\label{eq:potential}
 Q(B)_{ij}=\tfrac14\sum_{k=1}^4[B_{ik},B_{jk}],\qquad
 \FF(a,B)=-\frac1{2\sqrt2}
       \left(\pa{F_a^+}{B}-\tfrac13\pa{Q(B)}B\right).
\end{equation}
Unsubscripted spatial Sobolev structures use smooth background
connections in local lifts. Component $L^2$ norms $\|\cdot\|_2$ are
unweighted. The spatial metric and gradient are
\begin{equation}\label{eq:metric}
 \|(\alpha,b)\|_w^2=\|\alpha\|_2^2+\tfrac12\|b\|_2^2,\qquad
 \grad_w\FF=-\frac1{2\sqrt2}\big(d_a^*B,2(F_a^+-Q(B))\big).
\end{equation}
Thus the negative gradient equation on the real time line is the
Haydys--Witten (HW) equation up to constant time rescaling
\cite[Lemma 2.1]{I}. We will also use other metrics, specifying them each time.

Take an integer $m\ge5$ and Sobolev completions $H^m=W^{m,2}$ for
fields and $H^{m+1}$ for determinant-one unitary gauge transformations $\GG$.
The action is $z\cdot g=(g^{-1}ag+g^{-1}\dd g,g^{-1}Bg)$ in a frame.
Write $\BB^*$ for the open quotient of fields with stabilizer
$\{\pm1\}$, dividing the group by this ineffective centre. At a
smooth representative use the horizontal subspace
$\ker\mathcal D_z^*$ for the tangent, with
$\mathcal D_z\xi=(d_a\xi,[B,\xi])$ and adjoint taken in~\eqref{eq:metric}.
The slice and its horizontal projection are recalled in
Section~\ref{sec:stationary}.

Write $\bp_a=d_a^{0,1}$, $\Lambda=(\omega\wedge -)^*$, and use
$\dagger$ for the Hermitian adjoint, conjugating the form indices.
The circle acts by rotation on $B^{2,0}$ with the conjugate action on
$B^{0,2}$, fixing $a,\Lambda B$. The involution acts by pullback.
The critical points identify with the points of $X$ by
$\Phi=B^{2,0}/\sqrt2$ and the holomorphic structure $\bp_a$.
Section~\ref{sec:stationary} verifies this identification and the
normalization of the radial coordinate $r=\|B\|_2$.
Write $C_R\subset X$ for the compact set with $r\le R$.

\bookmark[level=3,dest=mainthm.2]{Theorem B}
\begin{mainthm}\label{thm:chart}
For every $0<R<\infty$ there is a smooth complex surface $T$ with a
holomorphic function $s$ having zero scheme $M$. Put $W=ps$ on
$T\times\C_p$, identifying $\Crit W$ with $X$ along the zero section
and by a linear identification on each multiplier line. On a
neighbourhood $U$ of $C_R$ there is a real smooth embedding
$I:U\to\BB^*$ inducing the critical-locus identification and satisfying
\[
 \FF\circ I=u=\operatorname{Re} W,\qquad
 s=xy\ \text{near each node}.
\]
The involution on $T$ extends $h$ with $s\circ h=-s$, acting by
$(t,p)\mapsto(ht,-p)$ on the product. The embedding intertwines
this action and the circle acting by phase on $p$ and $\Phi$.
It lifts locally to families smooth in every spatial norm.

Write $Y=I(U)$ and let $N_y$ be the horizontal orthogonal complement
of $T_yY$ at $y\in Y$, with $N_y^j=N_y\cap H^j$ in its $L^2$ completion.
After shrinking about $C_R$ there are smooth finite-rank maps
$L_y:N_y^0\to T_yY$. For $S_y n=n-L_y n$ and the affine field
Hessian $J_y=D\grad_w\FF(y)$ one has
\begin{equation}\label{eq:skew}
 \dd\FF_y S_y=0,\qquad
 A_y=S_y^*J_y S_y:N_y^{j+1}\xrightarrow{\ \sim\ }N_y^j,\qquad
 \|A_y^{-1}\|_{H^j\to H^{j+1}}\le C_{j,R}
\end{equation}
for all integers $j\ge0$. The adjoint is for the weighted metric.
\end{mainthm}

The gap in~\eqref{eq:skew} concerns the sheared complement, even where
the kernel of $J_y$ on the quotient changes dimension. The constants
need not stay bounded as $R$ grows. Sections~\ref{sec:stationary}
and~\ref{sec:chart} prove the theorem.

\subsection{A local trajectory comparison}\label{sec:localintro}

Choose $D$ as in the second part of Theorem~\ref{thm:marks}, inside the
relative interior of $C_R$. In the chart of Theorem~\ref{thm:chart}
use the tube $\Psi(y,n)=[y+S_y n]$, taking horizontal representatives
in the affine field space, and identify $Y$ with $U$. Its projection
is denoted by $\pi_Y$. In the following result the metric is the
orthogonal sum, for a metric connection on $N$, of the original
vertical $L^2$ metric and a finite-dimensional metric scaled by a
large positive constant on the base.

\bookmark[level=3,dest=mainthm.3]{Theorem C}
\begin{mainthm}\label{thm:count}
There is a compact region $P_D\subset U$ obtained by removing transverse
blocks over small discs about the marks from a neighbourhood of $C_R$
with an outer truncation. One can choose a metric as above and a smooth
perturbation $k$ of the base potential arbitrarily small in $C^2(P_D)$, so
that the negative gradient trajectories of $\FF+k\circ\pi_Y$ in a
small tube over $P_D$ give a finite chain complex $\mathcal D_{*,D}$.
Its generators are the stationary points there, graded by the Morse
index of $u+k$ on the base. The differential counts oriented smooth
connecting trajectories confined to this tube, converging at both
ends, modulo gauge and time translation. With the cochain dual in
degree $a$ equal to $\Hom(\mathcal D_{a,D},\C)$, one has
\begin{equation}\label{eq:local}
 H^j(\mathcal D_{*,D}^{\vee}[3])\simeq \HH^j(X,D;\PP),\qquad
 \dim\HH^j(X,D;\PP)=
 \begin{cases}9&j=0,\\1&j=1,\\0&\text{otherwise}.\end{cases}
\end{equation}
\end{mainthm}

The discs provide exit faces for the descending field. A monotonicity
identity forces all counted lines into the zero section, including
those needed to check the differential. The proof occupies
Sections~\ref{sec:half} and~\ref{sec:morse}. The comparison is one of
graded vector spaces for fixed marks. Formula~\eqref{eq:motion}
computes the transport on the right. A moving-boundary trajectory
construction of that transport is a separate problem.

\subsection{The original metric on the full field space}\label{sec:din}

We now keep~\eqref{eq:metric}. In particular no hypothesis confines a
trajectory to the tube of Theorem~\ref{thm:count}. Define
\begin{equation}\label{eq:densities}
\begin{aligned}
 \phi(t)&=(1+t^4)^{1/4}-1,&
 \mathcal L(B)&=V^{-1}\int_S\phi(|B|)\,\dd V,\\
 \theta_0(r)&=\frac{r^2}{V+r^2},&
 \theta(B)&=V^{-1}\int_S\frac{|B|^2}{1+|B|^2}\,\dd V .
\end{aligned}
\end{equation}
Fix $0<\theta_*<\theta_0(R)$ and consider gauge-invariant perturbations
\begin{equation}\label{eq:pert}
 F_\lambda=\FF+\lambda\mathcal L+k_\lambda,\qquad
 |k_\lambda|+\|\grad_w k_\lambda\|_\infty\le C_0\lambda,\qquad
 k_\lambda=0\quad\text{on }\{\theta\ge\theta_*\}.
\end{equation}
The bounds hold on all smooth fields, with a spatial supremum on
the gradient. Put $b_0=\|\grad_w\FF\|_w$ and
$p_0(r)=\sqrt{2/V}\,\phi'(r/\sqrt V)$.

For trajectories write $F_t=\FF+\lambda(t)\mathcal L+k_t$, with
the subscript $t$ denoting the time profile. For a space-time
connection with the pulled-back determinant connection let $v=(\iota_{\partial_t} F,\nabla_t B)$ be covariant
velocity, where $F$ denotes curvature. Descent and energy are
\[
 v=-\grad_w F_t,\qquad \mathcal E(J)=\int_J\|v\|_w^2\,\dd t .
\]
In temporal gauge $v=\partial_t z$. For $F_t=\FF$ every smooth
finite-energy solution on the entire line is stationary modulo gauge
by Corollary~\ref{cor:rigid}. For Theorem~\ref{thm:ends} we take
smooth data that are autonomous
outside a compact time interval, with~\eqref{eq:pert} at positive
scales on the infinite ends. We impose the spatial bounds of
Section~\ref{sec:strip} and
\begin{equation}\label{eq:variation}
\begin{gathered}
 0\le\lambda(t)\le\eta,\qquad k_t|_{\{\theta\ge\theta_*\}}=0,\\
 \sup_{t,z}(|k_t(z)|+\|\grad_w k_t(z)\|_\infty)
 +\int\big(|\dot\lambda(t)|+\sup_z|\partial_t k_t(z)|\big)\,\dd t
 \le C_1\eta .
\end{gathered}
\end{equation}

\bookmark[level=3,dest=mainthm.4]{Theorem D}
\begin{mainthm}\label{thm:ends}
For all sufficiently small $\lambda>0$, on every sphere $r\ge R$ one has
\begin{equation}\label{eq:sharp}
 \|\grad_w F_\lambda\|_w^2\ge (1-C\lambda)b_0^2+\lambda^2 p_0(r)^2,
 \qquad 1-C\lambda>0 .
\end{equation}
The minimum gradient norm is $\lambda p_0(r)$, attained precisely
on the unperturbed critical fields at radius $r$.

For sufficiently small $\eta$, the slices of any smooth finite-energy
solution are precompact modulo gauge towards each autonomous infinite
end. Every limit is stationary for the end data. Isolated stationary
points imply convergence. Every such solution
on $\R$ satisfies
\begin{equation}\label{eq:whole}
 \mathcal E(\R)\le C\eta,\qquad \sup_t r(t)\le R+C\eta .
\end{equation}
As $\eta\to0$ all its slices lie in any prescribed open neighbourhood
of $C_R$ modulo gauge. No ratio bound on the two positive scales is
required.
\end{mainthm}

Sections~\ref{sec:exterior}--\ref{sec:continuation} prove this theorem.
The constant $C$ may change between estimates and is uniform for the
indicated bounds and fixed geometry. We use smooth convergence modulo
gauge, equivalently here the estimates and subsequence statements in
each fixed Sobolev order. Section~\ref{sec:continuation} constructs
nondegenerate end data, proves a one-sided crossing restriction and
specifies the extra uniformity needed for convergence to broken lines.

\section{Restriction to the smooth branches}\label{sec:marks}

We first explain why the arrow forgetting supports loses the entire
ideal $\mathfrak n$. We then use a different arrow, evaluation at points
of the branches. Its fibre detects the eight maps separately.

\subsection{The arrow forgetting supports}

Let $J=(\C\xrightarrow{1}\C)$, placed in degree zero. For any arrow
$V=(A\xrightarrow{v} B)$ the maps from $J$ to $V$ are parametrized by
$A$, and the maps from $V$ to $J$ by $B^\vee$. Thus $J$ is projective
and injective. The arrow category is hereditary. Indeed, the morphism
\[
 (A\xrightarrow{1} A)\oplus(0\longrightarrow B)\longrightarrow V
\]
given by the identity at the source and $(v,1)$ at the target is
a projective presentation with projective kernel $(0\to A)$.
Truncation triangles therefore split, since their connecting maps
between the cohomology objects lie in $\operatorname{Ext}^{\ge2}$.
Choose one such splitting of $\mathsf S(\PP)$.

Each $\mathsf S(N_i)$ factors through $\mathsf S(\C_{q_i})=J$.
In this splitting only degree zero can contribute on either side of
$J$. By \cite[Proposition 9.6]{II} the degree-zero arrow is
$(\C\xrightarrow{0}\C)$. A map from this arrow to $J$ is zero at the
source, and a map back is zero at the target. Their composite is zero.
This proves the assertion in the derived category. In particular two
isomorphisms $P\to\PP$ inducing the same isomorphism on the line
$\HH_c^{-1}$ induce the same isomorphism of support arrows.
Indeed their ratio belongs to $1+\mathfrak n$ by~\eqref{eq:algebra}.

\subsection{Evaluation at a triple point}

Put $U_i=\{q_i\}\cup M_i^\circ\cup M_{i+1}^\circ\cup L_i^\circ$.
These open sets cover $X$. Adjacent ones meet along a horizontal
punctured component, and there are no triple intersections. By
\cite[Proposition 9.3 and \S9, proof of Theorem F]{II} the sheaf is
locally $\C[1]$ on the smooth part, with trivial transport on each
punctured branch. For the vertical branch one can also use
$(x,py)$ as transverse coordinates everywhere off its origin.
The inclusion of a small punctured disc at an end into the corresponding
$\C^\times$ is a homotopy equivalence. Mayer--Vietoris, adjoining
these punctured components to a small neighbourhood of the triple point,
shows that restriction to the small neighbourhood induces an isomorphism
on derived sections.

We recall how the angular model of \cite[proof of Proposition 9.7]{II}
computes restriction. Write $z=(p,x,y)$ and measure angles in
$\mathbb T=\R/\Z$. The space of angles at the origin is
\[
 \Theta=\{(\theta_1,\theta_2,\theta_3)\in\mathbb T^3:
                 \theta_1+\theta_2+\theta_3=0\}.
\]
On the union of the three axes in a small polydisc retain the angles
also for the vanishing coordinates. The resulting space maps properly
to the axes. Its derived direct image of the constant sheaf gives
nearby cycles there, with specialization the unit map. Indeed in the
logarithmic cover the positive radii may be extended to zero with the
angles retained. Fixing the lifted sum of angles at zero contracts a
real factor. Over sufficiently small sectors in the nonzero coordinates
this computes the stalks, including the specialization of constants.
Radial contraction to the central torus gives, for singular cochains
$C^\bullet$ and $\widetilde C^\bullet=\operatorname{Cone}(\C\to C^\bullet)$,
\[
 \RR\Gamma(U_i,\PP)\simeq\PP_{q_i}
       \simeq\widetilde C^\bullet(\Theta)[2].
\]
Restriction to a point of a branch is pullback to the circle with the
corresponding angle fixed, reducing constants separately at that point.

Denote the integral angular classes by $e_j=\dd\arg(j)/(2\pi)$ for
$j=x,y,p$. They satisfy $e_x+e_y+e_p=0$. With transverse generators
$e_{xy}=e_x+e_y$ on both horizontal axes and $e_x$ on the vertical
axis, restriction in degree $-1$ has the form
\begin{equation}\label{eq:three}
 \C^3/\C(1,1,1)\longrightarrow\C^3,\qquad
 [a_x,a_y,a_p]\longmapsto(a_y-a_p,\ a_x-a_p,\ a_x-a_y).
\end{equation}
This follows by setting each fixed angular differential to zero in
turn. Restriction in degree zero to a whole punctured branch is an
isomorphism. In fact its preimage in the angular model retracts to
the torus parametrized by the base angle and one transverse angle,
a unimodular pair of coordinates on $\Theta$. Taking the cone removes
the pure base classes and retains their degree-two product with one
transverse factor.

\begin{lem}\label{lem:sections}
The two horizontal restrictions freely specify a class in
$\HH^{-1}(U_i,\PP)$. The map
$\HH^0(X,\PP)\to\HH^0(U_i,\PP)$ is an isomorphism for every $i$.
One can choose the branch bases so that degree $-1$ evaluation
at the sixteen marks is
\begin{equation}\label{eq:incidence}
 A:\C^8\longrightarrow\C^{16},\qquad
 (t_i)_i\longmapsto ((t_i)_i,(t_{i+1}-t_i)_i).
\end{equation}
\end{lem}
\begin{proof}
The first claim follows from~\eqref{eq:three}. Consequently the difference
map from the sum over $U_i$ to the sum over the overlaps is surjective in
degree $-1$. The Mayer--Vietoris sequence embeds the global degree-zero
group in the compatible tuples of local degree-zero classes. Since
restriction to each overlap is an isomorphism in this degree, a nonzero
tuple is nowhere zero. The global group is one-dimensional by
\cite[Proposition 9.6]{II}.

In the lowest degree, $-1$, a compactly supported global section has
zero value on the punctured vertical lines. Locally the kernel of their
restriction is the line $a_x=a_y$ in~\eqref{eq:three}, with equal horizontal
values. A nonzero compactly supported section exists by the same
proposition. Its values thus trivialize the horizontal lines
simultaneously. With these bases the vertical entries are differences,
after a separate rescaling on each vertical component. The horizontal
values can be chosen freely in ordinary cohomology by the first claim
and the equalizer description in the lowest degree.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=.92, markpt/.style={circle,draw=blue!50!black,fill=white,line width=1pt,inner sep=1.65pt}]
\foreach \i in {0,...,7}{
 \coordinate (q\i) at ({112.5-45*\i}:1.72);
 \coordinate (d\i) at ({112.5-45*\i}:2.67);
}
\foreach \i in {0,...,7}{
 \pgfmathtruncatemacro{\j}{mod(\i+1,8)}
 \draw[thick] (q\i) -- node[markpt]{} (q\j);
 \draw[thick] (q\i)--(d\i)--({112.5-45*\i}:3.05);
 \node[markpt] at (d\i) {};
 \fill (q\i) circle (2pt);
}
\node[below=3pt,xshift=3pt] at (q0) {$q_i$};
\node[below=3pt,xshift=-5pt] at (q1) {$q_{i+1}$};
\node[left] at (d0) {$d_i$};
\node[right] at (d1) {$d_{i+1}$};
\node[above] at (0,1.66) {$b_{i+1}$};
\node at (0,-.16) {$M$};
\begin{scope}[shift={(4,-.1)}]
\fill (0,.65) circle (2pt) node[right=6pt] {triple point of $X$};
\node[markpt] at (0,0) {};
\node[right=6pt] at (0,0) {marked smooth point};
\draw[thick] (-.15,-.65)--(.15,-.65);
\node[right=6pt] at (0,-.65) {smooth component};
\end{scope}
\end{tikzpicture}
\caption{Incidence of the branches. Each side represents a punctured
projective line and each outward segment a punctured multiplier line.
The three marks incident to a vertex give one relation in~\eqref{eq:incidence}.}
\label{fig:cycle}
\end{figure}

\subsection{The relative group and transport}

For $D$ as in the second part of Theorem~\ref{thm:marks} put
$F_i(D)=\HH^0(U_i,D\cap U_i;\PP)$. The marks are distributed as in
Figure~\ref{fig:cycle}. Their stalk complexes are concentrated in degree
$-1$. The evaluation sequence therefore gives
\begin{equation}\label{eq:seq}
 0\longrightarrow\coker A\longrightarrow H_D
 \longrightarrow\HH^0(X,\PP)\longrightarrow0 .
\end{equation}
The same sequence on $U_i$ has one-dimensional outer terms, by
\eqref{eq:three}. In particular $\dim H_D=9$ and $\dim F_i(D)=2$.
Let $r_i$ denote the isomorphism on degree zero in Lemma~\ref{lem:sections}
and let $\pi_i:F_i(D)\to\HH^0(U_i,\PP)$ be the quotient.

\begin{prop}\label{prop:fibre}
Restriction identifies $H_D$ with
\[
 \left\{(v_i)_i\in\bigoplus_i F_i(D):
          r_i^{-1}\pi_i(v_i)\text{ is independent of }i\right\}.
\]
This identification respects endomorphisms of $\PP$ and transport
as the marks move.
\end{prop}
\begin{proof}
The map of left terms in~\eqref{eq:seq} is an isomorphism onto the
sum of the eight local cokernels. Indeed, each local relation expresses
one distinct vertical entry in terms of two horizontal entries. The
common kernel of the eight relations on $\C^{16}$ is precisely
$\im A$. On the right the restriction map is the diagonal after
applying $r_i^{-1}$. Exactness proves the formula.

On the product of the sixteen punctured components, pull back the
counit from the constant complex with fibre $\RR\Gamma(X,\PP)$ to
$\PP$ along each evaluation map. The homotopy fibre of the resulting
map to the sum is locally constant, as both terms are locally constant.
The same construction on $U_i$ commutes with restriction. This proves
the assertions about transport and functoriality without any splitting
of the evaluation sequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:marks}]
For each $i$ separately transport its three points to the three positive
coordinate axes near $q_i$, all with coordinate $\delta>0$ small. The
specialization map for the linear function $p+x+y$ on the axes is
evaluation at this triple. This follows by lifting the punctured target
disc to its universal cover, on which the three branches are constant
families of points. Thus $F_i(D)$ identifies, functorially in the
coefficients, with the degree-zero group of the second vanishing cycles
in \cite[(9.8)]{II}. In the basis there,
\begin{equation}\label{eq:matrix}
 N_i|_{F_i(D)}=\begin{pmatrix}0&0\\1&0\end{pmatrix},
 \qquad N_j|_{F_i(D)}=0\quad(j\ne i).
\end{equation}
The first equality is \cite[(9.9)]{II}, since $N|_{U_i}=N_i|_{U_i}$.
The second follows from the support of the intervening skyscraper.
The image is the kernel of $\pi_i$, since $N_i$ kills the cohomology
of the vertex stalk and of the three smooth stalks.

Choose $v\in H_D$ mapping to a nonzero global class in~\eqref{eq:seq}.
Its restrictions all project to nonzero classes. By
Proposition~\ref{prop:fibre} and~\eqref{eq:matrix}, the vectors
$v,N_1v,\ldots,N_8v$ form a basis. Thus $a\mapsto av$ identifies the
left regular module with $H_D$. The choice of $v$ matters. For a fixed
nonzero quotient class, $1+\mathfrak n$ acts simply transitively on its lifts.

Deleting any one row of $A$ leaves rank eight. Indeed a missing horizontal
coordinate can be recovered from a neighbour and their difference.
Any further projection can only decrease the dimension of the cokernel,
now at most seven. Every $N_i$ kills this cokernel and the one-dimensional
quotient, so the eight maps cannot be independent. Multiple points in
one component do not repair this loss. For a fixed configuration join
the points in that component by a compact contractible tree inside it.
Evaluation factors through sections on the tree, whose restrictions to
the individual points are natural quasi-isomorphisms. Under these
identifications the map is diagonal. Subtract its first entry from the
others. The extra terms in the fibre are shifted copies of sections on
the tree, on which all $N_i$ vanish. This proves the asserted criterion.

For clarity we compute the sense of rotation in~\eqref{eq:motion}.
Use coefficients $\exp(2\pi i t_j)$ on $z_j$ in the linear function,
with independent winding numbers $k_j$. A point over $\delta$ has
angle $-t_j$. In coordinates $(\theta_1,\theta_2)$ on $\Theta$, the
three oriented circles of restriction are parametrized by
\[
 u\longmapsto(-t_1,-u),\qquad
 u\longmapsto(u,-t_2),\qquad
 u\longmapsto(t_3-u,u),\qquad u\in\mathbb T.
\]
Their homology classes sum to zero. The dual of $F_i(D)$ is the
second homology of the mapping cone of the map from their disjoint
union to $\Theta$. In this degree reducing constants separately does
not change the group. A basis consists of the torus class and a lift
of the sum of the three circle cycles. Transport of the lift adds the
swept surfaces to its filling chain, by the boundary formula for the
product of an interval and a cycle. With the interval first their
degrees are $k_1,k_2,k_3$, by the three displayed parametrizations.
On the dual basis take the inverse transpose, giving
$1-(k_1+k_2+k_3)N_i$ by~\eqref{eq:matrix}. This is the moving-circle
calculation of \cite[Proposition 9.7]{II} with the last two phases
allowed to vary independently.

A positive point turn means a coefficient winding of $-1$. A horizontal
turn about one endpoint is a negative turn about the other. Applying
Proposition~\ref{prop:fibre} gives both formulas in~\eqref{eq:motion}.
The vertical product is $1+N=-\tau^{-1}$ by~\eqref{eq:algebra}.
\end{proof}

In particular the monodromy group of this family is
$1+\bigoplus_i\Z N_i$. No lift of a nonzero class on the right
of~\eqref{eq:seq} is flat over the configuration space.

\subsection{Monodromic mixed Hodge modules and the monodromy filtration}
\label{sec:hodge}

Dimensional reduction kills the eight maps already over the curve
$M$. We compare two ways of retaining them. The first uses the
weight filtration of the relative group. The second uses the
monodromy filtration of the coefficients on $X$.

In this subsection we use rational coefficients. For a complex
algebraic variety $Y$ write $\mathbb Q_Y$ for its constant Hodge
complex and $\mathbb D$ for Verdier duality. Write
$P(k)=P\otimes\mathbb Q(k)$ for the Tate twist, with
$\mathbb Q(k)=(2\pi i)^k\mathbb Q$ of weight $-2k$.
We use the perverse heart $\operatorname{MMHM}(Y)$ of monodromic
mixed Hodge complexes as in \cite[\S5.2.1]{BDIKP}. Its objects consist
of a mixed Hodge module $P$, a finite-order automorphism $T_s$
and a nilpotent map $\ell:P\to P(-1)$ with
$T_s(-1)\ell=\ell T_s$.
Forgetting the operators and taking the underlying rational perverse
sheaf gives an exact faithful functor on the heart
\cite[\S2.8]{BBDJS}, \cite[(5.2.1.1)]{BDIKP}. Write
$\operatorname{rat}_{\C}$ for its complexification.

Put $\mathfrak X=T^*[-1]M$, with truncation $X$ and projection
$\rho:X\to M$. Let $\varphi_{\mathfrak X}$ be the Donaldson--Thomas
module for the cotangent orientation of Section~\ref{sec:data}
\cite[Theorem 6.9 and \S6.4]{BBDJS}, \cite[\S6.2.1]{BDIKP}.
Use the monodromic tensor product with a coefficient on a point
\cite[\S2.9]{BBDJS}, \cite[\S\S5.2.4--5.2.6]{BDIKP}. Set
\[
 \mathbb L=\mathbb Q(-1)[-2],\qquad
 \mathsf T=\mathbb L^{1/2}[1],\qquad
 \PP^{\mathrm H}=\varphi_{\mathfrak X}\otimes\mathsf T .
\]
Here $\mathsf T$ is the degree-zero line $(\mathbb Q(0),-1,0)$
from the vanishing cycles of $z^2$, with
$\mathsf T^{\otimes 2}=\mathbb Q(-1)$. The tensor product is taken
before forgetting monodromy. Choosing a Betti basis of $\mathsf T$
identifies $\operatorname{rat}_{\C}\PP^{\mathrm H}$ with $\PP$ and the
monodromy with $-\tau=1-N$.

For $b\in X^\circ$ the stalk of $\PP^{\mathrm H}$ at $b$ is $\mathbb Q[1]$.
Indeed the chart with zero potential on a curve has coefficient
$\mathsf T^{-1}[1]$ before tensoring. On a punctured multiplier line
put $x'=px$. The transverse product $x'y$ is a sum of two squares
in linear coordinates. Its two factors $\mathsf T$ from Thom--Sebastiani
cancel two of the three inverse factors from the normalized
threefold chart \cite[(2.24) and Theorem 2.24]{BBDJS}.
The orientation line at the mark has type $(0,0)$.

For positive target transport put $\mathcal N=-\ell$ on $\PP^{\mathrm H}$.
Use $e_{-1}=(2\pi i)^{-1}$ as the Betti basis of $\mathbb Q(-1)$.
By \cite[Example 2.23 and the formula after (2.25)]{BBDJS} we have
\begin{equation}\label{eq:hodgelog}
 \mathcal N:\PP^{\mathrm H}\longrightarrow\PP^{\mathrm H}(-1),\qquad
 \operatorname{rat}_{\C}(\mathcal N)
 =-\log(-\tau)\otimes e_{-1}
 =N\otimes e_{-1}.
\end{equation}
The last equality uses $N^2=0$. The image
$\mathscr I=\im\mathcal N\subset\PP^{\mathrm H}(-1)$ is supported at the eight
points by \eqref{eq:algebra} and the image description preceding it.
Thus $\mathscr I=\bigoplus_i \mathscr I_i$ canonically by support
\cite[Theorem 2.19(iv)]{BBDJS}, where $\mathscr I_i$ is a line at $q_i$.
Insert the projection onto $\mathscr I_i$ in the image
factorization to obtain $\mathcal N_i:\PP^{\mathrm H}\to\PP^{\mathrm H}(-1)$.
These are morphisms in the monodromic heart, since the logarithm
commutes with the operators and they preserve the point summands.
In the Tate basis of \eqref{eq:hodgelog} they realize the eight $N_i$.

\begin{prop}\label{prop:hodgeloss}
In monodromic mixed Hodge complexes on $M$ one has
\[
 \RR\rho_!\mathcal N_i=0,\qquad \RR\rho_*\mathcal N_i=0
 \quad\text{for every }i .
\]
For each $i$, the induced map from the arrow
$\RR\Gamma_c(X,\PP^{\mathrm H})\to\RR\Gamma(X,\PP^{\mathrm H})$ to its
twist by $(-1)$ is zero in the homotopy category of arrows of
monodromic mixed Hodge complexes.
\end{prop}
\begin{proof}
The projective curve $M$ is a local complete intersection of virtual
dimension one, with equation $xy=0$ at each node
\cite[Proposition 9.3]{II}. For its full shifted cotangent space,
monodromic dimensional reduction
\cite[(6.2.1.4)]{BDIKP}, \cite[Theorem 2.5, (2.6)]{DHKSV}
and the projection formula for the invertible coefficient $\mathsf T$ give
\begin{equation}\label{eq:hodgered}
 \RR\rho_!\PP^{\mathrm H}\simeq\mathbb Q_M[1],\qquad
 \RR\rho_*\PP^{\mathrm H}\simeq(\mathbb D\mathbb Q_M)(-1)[-1].
\end{equation}
Indeed the factors before tensoring are $\mathbb L^{-1/2}$ and
$\mathbb L^{1/2}$, respectively. Both objects lie in the perverse
heart. For the constant sheaf shifted by one the only costalk
condition at a node is the vanishing of degree-zero local cohomology
of the unshifted sheaf, since no nonzero locally constant section is
supported at the node. The second assertion follows by duality.

After forgetting the Tate line, each Betti endomorphism on either
side of \eqref{eq:hodgered} is scalar by connectedness of $M$ and
duality. The maps induced by $\mathcal N_i$ restrict to zero off
$q_i$ by their factorization through $\mathscr I_i$. Hence both scalars vanish.
Faithfulness applies here because the source and target of each map
lie in the heart.

Consider the natural arrow $\RR\rho_!\PP^{\mathrm H}\to\RR\rho_*\PP^{\mathrm H}$
over $M$. In the category of arrows of monodromic mixed Hodge complexes,
with the pointwise $t$-structure, it and its twist lie in the heart.
Negative Ext groups between heart objects vanish, so a morphism
between these arrows is determined by its two components.
Both vanish by the preceding argument. Since $M$ is proper, taking
derived sections of this arrow over $M$ gives the arrow from
compactly supported to ordinary sections over $X$.
\end{proof}

To retain the point contributions we first use the marked group.
Let $D$ have one point on each component of $X^\circ$ as in
Theorem~\ref{thm:marks}, and let $j_D:X\setminus D\hookrightarrow X$.
After forgetting the operators we use the mixed Hodge structures
\[
 \HH^j(X,D;P)=\HH^j(X,j_{D!}j_D^*P),\qquad
 H_D^{\mathrm H}=\HH^0(X,D;\PP^{\mathrm H}).
\]
Write $W_\bullet$ for the weight filtration.
Localization identifies $H_D^{\mathrm H}\otimes_{\mathbb Q}\C$ with
$H_D$. Each $\mathcal N_i$ induces a map to $H_D^{\mathrm H}(-1)$.

\begin{prop}\label{prop:markedweights}
There is an exact sequence of mixed Hodge structures
\begin{equation}\label{eq:markedweights}
 0\longrightarrow\mathbb Q(0)^{\oplus8}
 \longrightarrow H_D^{\mathrm H}
 \longrightarrow\mathbb Q(-1)\longrightarrow0 .
\end{equation}
The first term is $W_0 H_D^{\mathrm H}=W_1 H_D^{\mathrm H}$.
The eight induced maps
\[
 \Gr_2^W H_D^{\mathrm H}\longrightarrow
 (\Gr_0^W H_D^{\mathrm H})(-1)
\]
form a basis of the space of morphisms of mixed Hodge structures
between these two objects.
\end{prop}
\begin{proof}
Since $M$ is proper, \eqref{eq:hodgered} gives
\[
 \HH^j(X,\PP^{\mathrm H})\simeq H^{1-j}(M,\mathbb Q)^\vee(-1).
\]
On normalizing $M$, the difference of the two branch values at
each node gives the exact sequence
\[
 0\to H^0(M,\mathbb Q)\to \mathbb Q(0)^8
 \xrightarrow{\Delta}\mathbb Q(0)^8\to H^1(M,\mathbb Q)\to0,
 \qquad \Delta(t)_i=t_{i+1}-t_i .
\]
Indeed the normalization is a disjoint union of projective lines.
Thus $H^1(M,\mathbb Q)=\mathbb Q(0)$ and restriction gives
$H^2(M,\mathbb Q)=\mathbb Q(-1)^8$. The degree $-1$ and $0$
groups on $X$ are consequently $\mathbb Q(0)^8$ and $\mathbb Q(-1)$.
On $D$ only degree $-1$ occurs, with group $\mathbb Q(0)^{16}$.
Evaluation has rank eight by \eqref{eq:incidence}, so the localization
sequence gives \eqref{eq:markedweights}, the rational Hodge version
of \eqref{eq:seq}. The weights follow by strictness.

Each $\mathcal N_i$ kills the subobject and acts by zero on the
quotient, by restriction to $D$ and Proposition~\ref{prop:hodgeloss},
respectively. Thus it factors from the quotient to the twisted
subobject. The eight factorizations are independent after
complexification by Theorem~\ref{thm:marks} and \eqref{eq:hodgelog}.
Their source and target are one and eight copies of $\mathbb Q(-1)$,
respectively, which proves the assertion.
\end{proof}

The sum of the eight maps on the marked group has rank one.
After untwisting, their individual images span $W_0H_D^{\mathrm H}$.
The weight filtration thus differs from the monodromy filtration of
the sum, whose three graded dimensions are $1,7,1$.

We next dispense with the marks by taking the monodromy filtration
on the coefficient module itself. Centre this filtration at zero.
Since $\mathcal N(-1)\circ\mathcal N=0$, it is given by
\begin{equation}\label{eq:monfil}
 0=\mathscr M_{-2}\subset
 \mathscr M_{-1}=\mathscr I(1)\subset
 \mathscr M_0=\ker\mathcal N\subset
 \mathscr M_1=\PP^{\mathrm H} ,
\end{equation}
extended constantly at both ends. Indeed $\mathcal N$ lowers the
index by two with twist $(-1)$ and identifies the top quotient
with the twisted bottom term. Write
$G_k=\Gr_k^{\mathscr M}\PP^{\mathrm H}=\mathscr M_k/\mathscr M_{k-1}$.

\begin{prop}\label{prop:unmarked}
With $\mathbb Q_{q_i}$ extended by zero to $X$, one has
\[
 G_1\simeq\bigoplus_i\mathbb Q_{q_i}(-1),\qquad
 G_{-1}\simeq\bigoplus_i\mathbb Q_{q_i}.
\]
Under the identification $G_1\simeq G_{-1}(-1)$ induced by $\mathcal N$,
the eight maps
\[
 \HH^0(X,G_1)\xrightarrow{\ \Gr^{\mathscr M}\mathcal N_i\ }
 \HH^0(X,G_{-1})(-1)
\]
are the projections onto the eight point summands.
\end{prop}
\begin{proof}
By construction $G_1\simeq \mathscr I$ and $G_{-1}=\mathscr I(1)$.
We determine the Tate type of each $\mathscr I_i$ using the marks only in
the proof. The map induced by $\mathcal N_i$ on $H_D^{\mathrm H}$
factors through $\HH^0(X,D;\mathscr I_i)=\HH^0(X,\mathscr I_i)$ since $q_i\notin D$.
It is nonzero by Proposition~\ref{prop:markedweights}. By naturality
of localization, the first map of this factorization is the composite
\[
 H_D^{\mathrm H}\longrightarrow\HH^0(X,\PP^{\mathrm H})
 \longrightarrow\HH^0(X,\mathscr I_i).
\]
The second arrow is therefore a nonzero map from $\mathbb Q(-1)$
to a line, hence an isomorphism. On $\mathscr I$ we have $T_s=1$
by unipotence and $\ell=0$ since $\mathcal N(-1)\mathcal N=0$. Thus both
decompositions hold in the monodromic heart.
Each $\mathcal N_i$ kills $\ker\mathcal N$ and
factors through the $i$-th projector of $\mathscr I$. Taking sections of
the point summands preserves these projectors.
\end{proof}

\newpage
The two calculations are related by the factorization
\[
 \Gr_2^W H_D^{\mathrm H}\xrightarrow{\ a\ }\HH^0(X,\mathscr I)
 \xrightarrow{\ \operatorname{pr}_i\ }\HH^0(X,\mathscr I)
 \xrightarrow{\ b\ }(\Gr_0^W H_D^{\mathrm H})(-1).
\]
Here $a$ is induced by $\PP^{\mathrm H}\twoheadrightarrow \mathscr I$ and has
nonzero projection to every summand by the proof above. The inclusion
$\mathscr I\hookrightarrow\PP^{\mathrm H}(-1)$ induces $b$ on relative cohomology.
On each summand its image lies in the twisted weight-zero subspace
because the corresponding component of $a$ is onto and the
composite is the map of Proposition~\ref{prop:markedweights}.
Those eight images span, so $b$ is an isomorphism.

Thus the projectors can be read off without marks by taking the
monodromy graded pieces on $X$ first. If one first applies
$\RR\rho_!$ or $\RR\rho_*$ and then forms the monodromy filtration,
only grade zero remains by Proposition~\ref{prop:hodgeloss}.
The marked calculation realizes all eight maps on a single relative
group. The Hodge filtration comes from the coefficients on $X$.
Theorem~\ref{thm:count} compares the underlying graded vector spaces.

\section{Critical fields and the change of nullity}\label{sec:stationary}

The special feature of the chosen metric is that $\Lambda^+$ is flat.
On the K3 cover the metric is hyperk\"ahler, with a parallel frame of
self-dual forms, by the Calabi conjecture and the K3 holonomy
description \cite[Theorem 3.1 and \S3.4]{Tosatti}.
Uniqueness in the pulled-back class gives the asserted invariance
under the deck transformation and the lift of $h$. The canonical
line of $S$ has order two. Its pullback has a parallel holomorphic
volume form on which $\sigma$ acts by $-1$.

\subsection{A norm identity and rigidity of trajectories}

We use $\nabla_a$ for the covariant derivative including the
Levi-Civita connection on form indices. We give the norm identity
preceding \cite[Proposition 4.2]{Hay} in the normalization
of~\eqref{eq:metric}. We will use it along trajectories as well as
at stationary fields.

\begin{lem}\label{lem:weit}
With $b_0=\|\grad_w\FF(a,B)\|_w$ one has
\begin{equation}\label{eq:weit}
\begin{aligned}
 16b_0^2
 &=2\|d_a^*B\|_2^2+4\|F_a^+-Q(B)\|_2^2\\
 &=\|\nabla_aB\|_2^2+4\|F_a^+\|_2^2+4\|Q(B)\|_2^2 .
\end{aligned}
\end{equation}
\end{lem}
\begin{proof}
The scalar trilinear form obtained by pairing the polarization of
$Q$ with a third self-dual form is symmetric. This follows by cyclic
invariance of trace in the three self-dual components. It gives
\eqref{eq:metric}, self-adjointness of $(dQ)_B$, and
$(dQ)_BB=2Q(B)$. On self-dual forms the covariant Hodge Laplacian
is $2d_a^+d_a^*$, with $d_a^+$ the self-dual projection of $d_a$.
The background curvature term vanishes, as is seen on the parallel
frame upstairs. Commuting covariant derivatives in a normal frame gives
\begin{equation}\label{eq:bochner}
 2d_a^+d_a^*B=\nabla_a^*\nabla_a B+4(dQ)_B F_a^+ .
\end{equation}
Indeed the remaining curvature term in positions $i,j$ is
$\sum_k([F_{ki},B_{kj}]-[F_{kj},B_{ki}])$. The anti-self-dual
part drops out since the self-dual and anti-self-dual skew matrices
commute. The remaining sum is the derivative in~\eqref{eq:potential}
multiplied by four. Pairing with $B$ gives
$8\pa{F_a^+}{Q(B)}$ in addition to the derivative norm. This cancels
the cross term in the first line of~\eqref{eq:weit}.
\end{proof}

\begin{cor}\label{cor:rigid}
In the geometry of Section~\ref{sec:gauge}, every smooth solution of
the unperturbed equation $v=-\grad_w\FF$ on $\R\times S$ with
$\mathcal E(\R)<\infty$ is stationary modulo gauge. No bound on
$\|B(t)\|_2$ or convergence at either end is assumed.
\end{cor}
\begin{proof}
Work in temporal gauge and write $f(t)=\FF(z(t))$ and $r(t)=\|B(t)\|_2$.
The two lines of~\eqref{eq:weit} bound both $\|F_a^+-Q(B)\|_2$ and
$\|F_a^+\|_2$ by $2\|v(t)\|_w$. Since
\[
 F_a^+-\tfrac13 Q(B)=\tfrac23 F_a^++\tfrac13(F_a^+-Q(B)),
\]
the formula for $\FF$ in~\eqref{eq:potential} gives
\[
 |f(t)|\le \tfrac1{\sqrt2}\,r(t)\|v(t)\|_w .
\]
By~\eqref{eq:metric}, $\|\partial_t B\|_2\le\sqrt2\|v\|_w$.
Integration and Cauchy--Schwarz give
$r(t)\le r(0)+\sqrt{2|t|\,\mathcal E(\R)}$.

Now $f'(t)=-\|v(t)\|_w^2$. If $f(t_0)>0$, then $f(t)\ge f(t_0)$
for $t\le t_0$. If $f(t_0)<0$, then $f(t)\le f(t_0)$ for $t\ge t_0$.
In either case the two bounds above give
$\|v(t)\|_w^2\ge c/(1+|t|)$ for some $c>0$ on the corresponding
half-line, contradicting finite energy. Thus $f\equiv0$ and $v\equiv0$.
\end{proof}

The fixed rank, determinant and second Chern class determine the
smooth bundle with its determinant identification. Indeed the bundle
of determinant-compatible isometries between two candidates has
fibre $\mathrm{SU}(2)=S^3$. The only obstruction to a section on this
four-manifold is the difference of their second Chern classes, up to
sign. To see this, match unit first columns on the three-skeleton.
The determinant determines the second column, and the difference of
the degrees on each attaching three-sphere is the difference of the
Euler obstruction cocycles for the two complex rank-two bundles.
In particular a lift of $h$ compatible with the determinant exists,
and the induced map on the quotient is independent of that lift.

Recall that the trace of $F_a^+$ is zero. Every critical connection
is ASD, with $B$ parallel and $Q(B)=0$. Conversely these conditions
suffice. These fields have smooth representatives even in the Sobolev quotient.
In a ball take a small Coulomb gauge for the connection
\cite[Theorem B]{Wehrheim}. The ASD equation and the divergence row
bootstrap the connection to smoothness, and parallelism does the same
for the field. Equivalently at an irreducible pair one may use a smooth
nearby reference pair in the real slice below. The implicit function
theorem with the reference as a parameter applies at the original
pair since the gauge Laplacian there is invertible. With smooth reference,
the slice and gradient equations have injective first-order symbol and
derivative-free nonlinear terms, so elliptic estimates increase the
Sobolev order successively. Reducible ASD connections are excluded by
the stability argument below, which can use the local smooth gauges
and their smooth transition functions.
By the Hermitian--Einstein correspondence
\cite[Theorem 3.1, one vertex without arrows]{AG}, the ASD connections
with our determinant give precisely the points of $M$. Indeed the
slope is zero, and the choice of $H$ makes every polystable bundle of
this type stable. One normalizes the determinant metric by a constant.
In particular every such connection is irreducible.

The $\omega$ component of a parallel $B$ vanishes by irreducibility.
Its $(2,0)$ component is a holomorphic trace-free $K_S$-valued
endomorphism. By \cite[Propositions 9.2--9.3]{II} the latter space
vanishes off the eight bundles $E_i$ corresponding to $q_i$, and is
a complex line at each $E_i$. On $K$ each of these bundles splits as
a line and its deck translate, with the lifted ASD connection the sum
of their Hermitian--Einstein connections. The diagonal trace-free
matrix times the parallel volume form descends and spans the line.
The corresponding real fields are parallel with commuting components.
This proves the stated identification with $X$. At these points
$B=\sqrt2(\Phi-\Phi^\dagger)$ and $r=2\|\Phi\|_2$ by type
orthogonality, using $\tr(uv^\dagger)$ on complex coefficients. On the cover the
values of every such field lie in the same parallel real diagonal
line in $\su E_i$. Two independent parallel adjoint directions would
generate a parallel frame by taking their bracket and force projective
flatness, impossible since
\begin{equation}\label{eq:charge}
 \kappa=c_2(E)-c^2/4=1 .
\end{equation}

\subsection{The kernel on the quotient}

The local real slice at $z$ is obtained by imposing
$\mathcal D_z^*(z'-z)=0$. The equation in the gauge parameter has
invertible derivative $\mathcal D_z^*\mathcal D_z:H^{m+1}\to H^{m-1}$
by irreducibility and ellipticity. Local uniqueness modulo the centre
also holds for gauge transformations outside the identity chart.
Indeed, for two sequences of fields tending to $z$, intervening
unitaries satisfy $\dd g=g a'-a g$. Unitarity and this equation give
bounds through $H^{m+1}$ by bootstrapping. After taking a subsequence,
strong $H^m$ convergence and the equation give strong $H^{m+1}$
convergence to a stabilizer. The same argument separates distinct
orbits. The horizontal projection at a smooth field is
\begin{equation}\label{eq:hor}
 P_z=1-\mathcal D_z(\mathcal D_z^*\mathcal D_z)^{-1}\mathcal D_z^* .
\end{equation}
Along smooth finite-dimensional families it varies smoothly on every
fixed Sobolev level, by the elliptic inverse formula. These statements
also apply to local smooth families of lifts.

\begin{prop}\label{prop:nullity}
At $q_i$ the horizontal Hessian has real nullity six. On $X^\circ$
its kernel is the tangent plane of the corresponding branch.
\end{prop}
\begin{proof}
At a critical field the Hessian kills gauge directions. To compute its
kernel modulo gauge we may take $d_a^*\alpha=0$ for a variation
$(\alpha,b)$, using irreducibility of $a$. This slice need not be
horizontal for the pair. Taking the quadratic part of~\eqref{eq:weit}
gives exactly
\[
 d_a^+\alpha=0,\qquad
 \nabla_a b+[\alpha,B]=0,\qquad (dQ)_B b=0.
\]
In the middle equation the two terms are orthogonal, since
$\nabla_a B=0$ and $d_a^*\alpha=0$. Thus $b$ is parallel.
When $B\ne0$ the pullback of $\alpha$ to $K$ takes values in the
parallel diagonal line. In its parallel frame this is a coclosed real
one-form with anti-self-dual derivative. Stokes' theorem applied to
$\dd\alpha\wedge\dd\alpha$ gives $\dd\alpha=0$, and $b_1(K)=0$
gives $\alpha=0$. All parallel $b$ are tangent to the multiplier line.

When $B=0$, the K\"ahler identities identify the connection kernel with
the realification of $H^{0,1}(S,\End_0 E)$. In fact
$\bp_a\alpha^{0,1}=0$ comes from the $(0,2)$ component, and
$\Lambda d_a\alpha=d_a^*\alpha=0$ is equivalent to
$\bp_a^*\alpha^{0,1}=0$. By \cite[Proposition 9.3]{II} the complex
dimension is two at a node and one elsewhere. The parallel field
adds two real dimensions precisely at the nodes. Away from them
the bundle variation exhausts the kernel.
\end{proof}

\section{One chart over the cycle of curves}\label{sec:chart}

The multiplier direction at a node has to fit two descriptions. It is
a parallel field on the vertical line and a covector on the obstructed
bundle slice. A correction to the covector makes the differential of
the full functional vanish on the complementary directions. We first
perform this correction at each node, then join the charts by extending
a single transverse vector along each horizontal annulus.

\subsection{A chart along a multiplier line}

Write $D_a=\bp_a$, $\chi=\Lambda B/2$, so
$B=\chi\omega+\sqrt2(\Phi-\Phi^\dagger)$. For a $(2,0)$ form $\gamma$
and a $(0,2)$ form $\zeta$ with complex trace-free coefficients set
$[\gamma,\zeta]_S=\int_S\tr(\gamma\wedge\zeta)$. Put
$\mu=i\Lambda F_a+[\Phi,\Phi^\dagger]$, computing the commutator in a
unitary frame of $K_S$. By \cite[(2.2)]{I},
\begin{equation}\label{eq:real}
 \FF=\operatorname{Re}[\Phi,F_a^{0,2}]_S
       -\frac{i}{2\sqrt2}\int_S\tr(\mu\chi)\,\dd V .
\end{equation}
At $\mu=\chi=0$ the last term vanishes to first order. A change
of complex frame acts on $D_a$ and $\Phi$ together. It preserves
the complex pairing since it conjugates both factors.

We recall the local return to $\mu=0$. The complex gauge derivative
at a pair is $\mathcal R\xi=(D_a\xi,[\Phi,\xi])$,
with adjoint for the unweighted Hermitian products induced by
$\tr(uv^\dagger)$. At $\mu=0$, differentiation in
the Hermitian direction $\sigma_0$ gives $-2\mathcal R^*\mathcal R\sigma_0$ by
\cite[(2.2)]{I}, where $\mathcal R^*\mathcal R$ preserves Hermitian elements by
unitary equivariance of $\mu$. At our base pairs the trace-free
kernel is zero by stability. Thus $-2\mathcal R^*\mathcal R$ from $H^{m+1}$ to
$H^{m-1}$ is an elliptic isomorphism on Hermitian parameters. The
implicit function theorem gives a small positive gauge
$\exp\sigma_0$ returning nearby pairs to $\mu=0$. Two nearby choices
in the same local complex orbit give the same unitary class, by polar
decomposition and uniqueness. For smooth finite-dimensional data this
solution is smooth in every spatial norm. Indeed in the fixed complex
frame the highest metric term for the positive metric matrix $H_0$ is
$H_0^{-1}i\Lambda\bp\partial H_0$, up to sign, with at most first
derivatives of $H_0$ elsewhere. Multiplication by $H_0$ and elliptic
regularity increase the order successively. Differentiating the
invertible equation gives the same regularity with parameters.

\begin{lem}\label{lem:node}
Over a node and any fixed compact multiplier disc there is an embedding
with $\FF\circ I=\operatorname{Re}(pxy)$. Locally along it there is
a retraction $\rho_0$ to the parameters such that
\[
 \dd\FF_{I(t,p)}=\dd(\FF\circ I)_{(t,p)}\,\dd\rho_0,\qquad
 \rho_0 I=\id.
\]
Here $t$ is a two-dimensional complex parameter with coordinates $x,y$.
The rows of $\dd\rho_0$ along the image, including parameter derivatives,
are $L^2$ pairings with smooth fields.
\end{lem}
\begin{proof}
Fix the node connection $a_0$ and set $D_0=D_{a_0}$. Use the complex
slice $D_0^*\alpha=0$ on the connection alone, writing
$D_a=D_0+\alpha$. Gauge fixing uses the inverse of $D_0^*D_0$
on trace-free endomorphisms. It works along the whole multiplier
line because the slice condition ignores the field. In this slice put
\[
 \alpha=t+v,\qquad t\in\mathcal H^{0,1}_{D_0},\quad
 v\in V_0=\im(D_0^*:\Omega^{0,2}\to\Omega^{0,1}),\qquad
 P(t,v)=D_0(t+v)+(t+v)\wedge(t+v).
\]
Here $\mathcal H$ denotes harmonic forms, with coefficients in
$\End_0 E$. On the one-dimensional harmonic space in degree $(0,2)$
choose a basis vector $\zeta$, write $H_2$ for the harmonic coefficient
and put $\Pi=1-\zeta H_2$. The derivative
$D_0:V_0\cap H^m\to\Pi H^{m-1}$, using the closed Sobolev image,
is an isomorphism. Hence $\Pi P=0$ gives a unique holomorphic
$v=v(t)=O(|t|^2)$. At $(t,v(t))$ define
\begin{equation}\label{eq:covector}
 f(t)=H_2P(t,v(t)),\qquad
 \ell_t=H_2-H_2 P_v(\Pi P_v)^{-1}\Pi,\qquad
 [\beta_t,-]_S=\ell_t ,
\end{equation}
where $P_v$ is the partial derivative on $V_0$.
In particular $\ell_t(\zeta)=1$ and $\ell_t P_v=0$.

These covectors have smooth representatives. In fact
$v=-D_0^*G_2((t+v)\wedge(t+v))$ with $G_2$ the top-degree Green operator.
This increases regularity at each step. Moreover $P_v-D_0$ is
multiplication by smooth coefficients and $H_2D_0=0$. On $\im\Pi$,
factor $\Pi P_v$ as
$(1+\Pi(P_v-D_0)D_0^{-1})D_0$. The correction in parentheses and its
transpose relative to the complex bilinear pairing, after subtracting
the identity, gain one derivative. Invert first on $L^2$ for small
$t$ and use the gain repeatedly, also after parameter differentiation.
This proves the claim for the unique representative $\beta_t$.

The quadratic term $H_2(t\wedge t)$ is nondegenerate by the cup
calculation of \cite[Proposition 9.3, (9.4)]{II}. On the K3 cover it
pairs a degree-one class in one off-diagonal line with the deck
translate of a second such class by Serre duality. Interchange of
the degree-one classes and the deck action on the volume form each
contribute a minus sign, so this bilinear form is symmetric. There are two eigenlines of $h$ on the tangent, of signs
$+1,-1$, and the obstruction has sign $-1$. All projections can be
taken equivariant since scalar ambiguities act trivially in the adjoint
bundle. Thus in eigenparameters $a',b'$ the function $f$ equals
$b' g(a',(b')^2)$, with $\partial_1 g(0)\ne0$. Take $x=g(a',(b')^2)$,
$y=b'$. This gives $f=xy$ and $h(x,y,p)=(x,-y,-p)$.

Now set
\begin{equation}\label{eq:localpair}
 D_a=D_0+t+v(t),\qquad \Phi=p\beta_t .
\end{equation}
Return to $\mu=0$ and set $\chi=0$. At $t=0$ the harmonic dual
$\beta_0$ is parallel and diagonal upstairs. No metric correction is
needed for any $p$ on this axis. Compactness gives a common $t$
neighbourhood for a slightly enlarged closed disc. On the axis
$r=2|p|\,\|\beta_0\|_2$.

For any nearby field take the same connection slice and let $\rho_0$
read $t$ and $[\Phi,\zeta]_S$ there, ignoring $\chi$. Uniqueness gives
a well-defined germ modulo unitary gauge. At~\eqref{eq:localpair},
\[
 \delta[\Phi,P]_S
 = f(t)\,\delta p+p\ell_t(P_t\delta t+P_v\delta v)
 = f(t)\,\delta p+p\,\dd f(t)\delta t .
\]
The last equality follows by differentiating $P(t,v(t))=\zeta f(t)$.
Equation~\eqref{eq:real} proves the assertion for all real variations.
The infinitesimal change of slice contains
$(D_0^*D_a)^{-1}D_0^*$ in slice coordinates. It gains one order,
and substitution in the connection differentiates at most once.
The transposes carry smooth tests to smooth fields. This proves the
row assertion. The retraction supplies local embeddings, which agree
on a neighbourhood of the compact axis by uniqueness.
\end{proof}

\subsection{Extension along the horizontal components}

On $f=0$ the bundle slice of Lemma~\ref{lem:node} gives the two
branches with their analytic parameters. Indeed the holomorphic family
gives a map to the stable moduli space, with derivative the harmonic
class $t$. In the nodal chart of \cite[Proposition 9.3 and Corollary 9.5]{II}
this is an isomorphism on tangent spaces. Each branch therefore maps
isomorphically as a germ to a different branch. Holomorphic functions
on the node are pairs of functions with equal value at the origin,
so this is an isomorphism of germs. On a smooth part of $M$ the same
slice has no harmonic obstruction and one parameter. Local families
suffice throughout, since changes of lift by the centre act trivially
on adjoint fields.

Choose $0<\rho_-<\rho_+$ small, with branch coordinates valid on larger
discs, and $\delta<\rho_-^2$ positive. At each node take the block
\[
 |x|,|y|<\rho_+,\qquad |xy|<\delta.
\]
From each $M_i$ remove the two closed coordinate discs of radius $\rho_-$
and take the product with $|w|<\delta$. Glue on the two collars by
\begin{equation}\label{eq:plumbing}
 (z,w)=(x,xy)\quad\text{or}\quad (y,xy),
 \qquad \rho_-<|z|<\rho_+ .
\end{equation}
Within a node block the collars are disjoint. The graph of each
identification is closed in the product of its two open blocks,
since the two limiting circles belong to opposite blocks only.
Thus the open quotient is Hausdorff. It gives $T$ with $s=xy=w$.
Keep the multiplier $p$ unchanged throughout. On the annuli $h$ acts
on the base as on $M_i$ and changes the signs of $w,p$.

\begin{lem}\label{lem:extend}
The node embeddings extend over the horizontal annuli with
$\FF\circ I=\operatorname{Re}(pw)$. For fixed node data and fixed
collars the extensions constructed below admit relative homotopies,
after shrinking the common neighbourhood.
\end{lem}
\begin{proof}
Work on slightly enlarged closed annuli. Use local smooth ASD
representatives $a_z$ of the stable bundles and set $D_z=\bp_{a_z}$.
At fixed $z$ transfer the holomorphic data~\eqref{eq:localpair} to the
slice $D_z^*\alpha=0$ before solving the metric equation. First apply
a complex gauge depending on $z$ to match the connection at $w=0$.
Then solve the slice condition with a gauge equal to the identity
at zero. The latter depends holomorphically on $w$ by invertibility
of $D_z^*D_z$ on trace-free sections. These changes are independent
of $p$. With smaller overlaps if necessary, the prescribed ends have
\begin{equation}\label{eq:transverse}
 \begin{aligned}
 D_a&=D_z+w e(z,w), & \Phi&=p\beta(z,w),\\
 F_a^{0,2}&=wG(z,w), &G&=D_z e+w e\wedge e,\qquad
 [\beta,G]_S=1 .
 \end{aligned}
\end{equation}
Here $e,\beta$ are smooth in $z$ and holomorphic in $w$.
Divisibility follows from the value at zero, and the last equation
follows by invariance of the pairing. In particular $D_z e(z,0)\ne0$.
Changing the representative acts by the corresponding unitary
on these data, since slice representatives are unique locally.

Extend the harmonic part of $e(z,0)$ by a cutoff. Its coexact part
must remain nonzero. The spaces $\im D_z^*$ in degree $(0,1)$ vary
smoothly, as their projection is $D_z^*(D_zD_z^*)^{-1}D_z$ by vanishing
of the harmonic space in degree $(0,2)$. They have infinite rank.
Start with any cutoff extension fixed near the ends. On the remaining
compact region of real dimension $d$ choose finitely many smooth
sections with small supports so their values span at least $d+1$
real directions at each point. In a finite cover one can detect this
rank with $d+1$ smooth linear functionals on each patch. Perturb by
a real linear combination of the sections. Where all tested values
vanish, the derivative in the coefficients is onto. The common zero
set has dimension smaller than the coefficient space, so its projection
has measure zero by Sard's theorem. Arbitrarily small coefficients
therefore suffice simultaneously, preserving nonvanishing near the ends.

For equivariance the required rule is $e(hz,0)=-h_* e(z,0)$, with
$h_*$ denoting transport to the new representative. On a free annulus
apply the construction on the quotient with this sign. On a pointwise
fixed component, use the anti-invariant coexact subspaces. They have
arbitrarily large rank. Choose a ball on $S$ disjoint from its image,
take top-degree tests of disjoint supports there with nonzero
$D_z^*$-images, and antisymmetrize before applying $D_z^*$.
Independence persists on a neighbourhood. These are the two cases,
since the nontrivial involution of a component fixes only its two
endpoints \cite[Proposition 9.4]{II}.

Extend $e(z,w)-e(z,0)$ with invariant cutoffs in $z$ alone. For small
uniform $\delta$, $G$ is nowhere zero. In the middle choose the
normalized dual $\beta^0(z)$ of $G(z,0)$ by the Hermitian metric and
the pairing $[-,-]_S$. Set
\[
 \beta^{\rm mid}(z,w)=\frac{\beta^0(z)}{[\beta^0(z),G(z,w)]_S}.
\]
The denominator is one at zero. Interpolate with the prescribed end
covectors by a partition of unity in $z$, using them only on collars
where $e$ still equals the given extension. The equation $[\beta,G]_S=1$
is affine, so it persists. Both $G$ and $\beta$ transform with a minus
sign under transport from $(z,w)$ to $(hz,-w)$.

Finally solve $\mu=0$ for small $w,p$ and take $\chi=0$.
On overlaps these classes agree with the node maps by local uniqueness
of the positive gauge correction. Formula~\eqref{eq:real} now gives the
claimed restriction. A phase on $p$ leaves the metric equation unchanged,
so the map intertwines rotations. The real function itself need not be
rotation invariant. At the horizontal critical points the base direction
is harmonic, the $w$ direction has nonzero coexact component and the
$p$ direction is a nonzero Higgs variation. These are independent
modulo complex gauge, so also in the real quotient after correction.
This proves immersion along the critical set. It is injective there since the
core parametrizes distinct bundles and their parallel fields. On a slightly larger compact core any sequence of collisions
in shrinking neighbourhoods would limit to a single point of the core,
contradicting local embedding. Restricting to an open set with compact
closure in the injectivity neighbourhood gives the required embedding.

For two such extensions repeat the nonvanishing argument on the annulus
times an interval relative to its boundary, keeping the prescribed vector
at each end. Extend the higher terms by cutoffs and normalize the covectors
as above. The same argument for a compact parameter ball works with $d$
the dimension of the product. Here the prescribed data are actual collar vectors.
\end{proof}

\subsection{The complementary operator}

\begin{proof}[Proof of Theorem~\ref{thm:chart}]
Lemmas~\ref{lem:node} and~\ref{lem:extend} give the embedding.
In the parameter space the critical equations are $s=0$, $p\,\dd s=0$.
They give the whole indicated core of critical points. By
Proposition~\ref{prop:nullity}, at every such $y$,
\begin{equation}\label{eq:kernel}
 \ker(J_y|_{\ker\mathcal D_y^*})\subset T_yY .
\end{equation}
Indeed at a triple point the three axes consist of critical fields.
Their tangent planes span $T_yY$ and exhaust the kernel by the
nullity calculation. Elsewhere the single smooth branch supplies
the kernel. We construct the shear before estimating its compression.

Write $\Pi_y=P_y-P_{T_yY}$ with the second term the orthogonal tangent
projection. These projections give local trivializations of the
normal spaces $N_y^j$. For example parallel transport in a local
lift uses the generator $[\dot\Pi_y,\Pi_y]$. Use horizontal gauge
lifts on the base to define the metric connection globally. Changes
of lift add smooth multiplication terms, and transport is bounded on
each fixed Sobolev level. The projection is smooth there by~\eqref{eq:hor}.

On the node charts take $L_y=\dd I\,\dd\rho_0|_{N_y}$.
Elsewhere take coordinates $(z,\xi)$ with $\xi$ the four real
coordinates of $(w,p)$ and $u=\xi^\top Q_0\xi/2$ for a constant
invertible symmetric matrix $Q_0$. In a normal trivialization write
$b(z,\xi)n=\dd\FF_{I(z,\xi)} n$. Since $b(z,0)=0$,
\[
 b(z,\xi)n=\sum_{k=1}^4 \xi_k
                  \int_0^1(\partial_k b)(z,t\xi)n\,\dd t .
\]
Multiplying the column of integrals by $Q_0^{-1}$ gives the transverse
components of $L_y n$, with zero base component in $z$.
These linear functionals and all their parameter derivatives are
represented by smooth fields. The relation $\dd\FF_y(1-L_y)|_{N_y}=0$
is affine in $L_y$, so a partition of unity combines the choices.

At a critical point differentiate $\dd\FF_y S_y n=0$ along the graph.
The term from variation of $S_y n$ vanishes. Thus, for
$U_y(t,n)=t+S_y n$,
\begin{equation}\label{eq:cong}
 U_y^*J_y U_y=
 \begin{pmatrix}
  \operatorname{Hess}(\FF|_Y)&0\\
  0&A_y
 \end{pmatrix}
 \quad\text{on } T_yY\oplus N_y^1 .
\end{equation}
Indeed $J_y$ is horizontal on horizontal inputs at a critical point
and vanishes on the gauge directions by gauge invariance.
Its horizontal realization on $L^2$ with domain $H^1$ is self-adjoint
Fredholm. To see this, augment the full operator by
\[
 \begin{pmatrix}J_y&\mathcal D_y\\\mathcal D_y^*&0\end{pmatrix}.
\]
Its symbol is that of $d^*\oplus d^+$ and its adjoint up to invertible
constant weights. On the closed surface it is elliptic and formally
self-adjoint, hence self-adjoint with compact resolvent by the elliptic
estimate and weak regularity. At a critical point it splits off the
vertical and gauge block, invertible by the gauge Laplacian.
The triangular change $U_y$ and its inverse are bounded on $L^2$
and on $H^1$. Congruence gives a self-adjoint Fredholm operator with
domain $U_y^{-1}H^1$. By~\eqref{eq:kernel} its normal block is injective
and hence surjective. No inverse of the finite Hessian is used.

Continuity $H^1\to L^2$ and compactness give a common neighbourhood
with a uniform $L^2\to H^1$ inverse bound. Off the critical set,
$A_y$ remains symmetric with a bounded everywhere defined symmetric
inverse, hence is self-adjoint. To keep the same neighbourhood at
all orders write, on normal inputs,
\begin{equation}\label{eq:remainder}
 J_y n=A_y n+K_y n,\qquad K_y:H^j\to H^{j+1}.
\end{equation}
Terms from the shear and the tangent projection have smooth rows and
columns, by integration by parts. The vertical projection of $J_y n$
has the asserted gain by~\eqref{eq:hor} and the differentiated identity
\[
 \mathcal D_y^*J_y n
  =-(\dd\mathcal D_y[n])^*\,\grad_w\FF(y).
\]
Its right side is of order zero in $n$. The augmented elliptic estimate
on $(n,0)$ and induction now give
$\|n\|_{H^{j+1}}\le C_j(\|A_y n\|_{H^j}+\|n\|_2)$.
Weak regularity gives surjectivity at each level. Absorb the last
term with the order-zero inverse estimate to prove~\eqref{eq:skew}.
\end{proof}

The shear is relevant even in elementary linear algebra. For
$F(x,y)=x^2/2+xy$ on the plane and the graph $y=0$, orthogonal
normal compression is zero, while $S n=(-n,n)$ gives $S^*F''S=-1$.

\begin{cor}\label{cor:tube}
On a compact neighbourhood of the core, $\Psi(y,n)=[y+S_y n]$
defines tube coordinates for small $\|n\|_{H^m}$. Write
$\FF\circ\Psi=u+\mathcal B$. With vertical and horizontal derivatives
for the connection above and any fixed smooth base metric one has
\begin{equation}\label{eq:tube}
 \|\grad_V\mathcal B\|_w\ge c_0\|n\|_{H^1},\qquad
 |\dd_H\mathcal B|\le C\|n\|_{H^1}^2,\qquad
 \|\nabla_t A_{y(t)}\|_{H^1\to L^2}\le C|\dot y|.
\end{equation}
\end{cor}
\begin{proof}
The affine formula is equivariant under a change of lift. Its derivative
at zero is the invertible shear. The inverse function theorem and the
same compact-core injectivity argument as above give a tube. The
constant and linear terms of $\mathcal B$ in $n$ vanish and its
quadratic term is $\pa{n}{A_y n}_w/2$. The functional in affine
coordinates has degree at most three. The vertical gradient of the
cubic term is bounded in $L^2$ by $C\|n\|_{H^1}^2$ using
$H^1(S)\subset L^4(S)$. The gap absorbs this error. Horizontal
differentiation preserves the order of vanishing since the connection
is linear and bounded on $H^1$. Differentiating the operator in the
same trivializations gives the last bound.
\end{proof}

\section{Half-space supports on the common chart}\label{sec:half}

For $W=ps$ use the entire parameter model $T\times\C$, even though
the embedding into fields is only needed near a compact part. Write
$i:X\hookrightarrow T\times\C$ for the inclusion by the marking of
Theorem~\ref{thm:chart} and let
\[
 \mathcal Q=i^*\RR\underline\Gamma_{\{u\ge0\}}\C_{T\times\C}[3],
 \qquad u=\operatorname{Re}W .
\]
We first compare this complex with $\PP$. The sign around the cycle of
components affects the comparison even though it cannot be tested on
a single stalk.

\begin{prop}\label{prop:half}
There is an isomorphism $\mathcal Q\simeq\PP$. Once generators of
$\HH_c^{-1}$ on both sides are matched, the induced isomorphism of
derived support arrows is independent of the choice.
\end{prop}
\begin{proof}
Choose a lift of the negative open half-plane to the logarithmic cover
and a path from the reference ray to that lift. Restricting from the
cover to the lift compares nearby cycles with the restriction of the
derived direct image from $\{u<0\}$, as in the description of nearby
cycles in \cite[Definition 4.11]{Max}. This map is an isomorphism here.
Locally the function is a product of two or three coordinates. In a
polydisc the logarithms of their positive radii range over a convex
set. The lifted total angle ranges over $\R$ or an interval, leaving
the same torus of remaining angles. Restriction thus induces an
isomorphism on a neighbourhood basis and respects specialization.
Taking the fibre in the support triangle gives
$\mathcal Q\simeq(\phi_W\C)[2]|_X$.

On each node neighbourhood including the full multiplier line,
the oriented chart for $\PP$ is also a product $p'x'y'$ by
\cite[Proposition 9.3]{II}. The orientation torsor trivializes on
this contractible union of axes. After ordering the branches the
marking reads $x'=a(x)x$, $y'=b(y)y$, $p'=c'p$ for holomorphic units
$a,b$ and a constant $c'\ne0$. The last formula follows from linearity
in the Higgs field on the axis. Use these three formulas on a product
neighbourhood. The potentials differ by the unit $c'a(x)b(y)$.
Adding a logarithm of the unit to the logarithm of the value gives
an isomorphism of covers respecting the specialization maps. The
choice of logarithm need not be unique.

On the two horizontal collars the ordered transverse pair is always
$(w,p)=(xy,p)$. The negative plane of $\operatorname{Re}(wp)$ given by
$p=-\bar w$ has the orientation of the $w$-plane. Use $e_w$ for the
corresponding circle generator. Multiplying the two factors by reciprocal
units preserves this transverse orientation, even for winding units.
Interchanging the factors would reverse it, since $e_p=-e_w$ on the
transverse Milnor circle. The gluing~\eqref{eq:plumbing} keeps the order.
By~\eqref{eq:three}, a lowest-degree class with zero vertical value
has the same value on both horizontal collars. Thus the horizontal
generator extends round the cycle, giving a generator of
$\HH_c^{-1}(X,\mathcal Q)$. In detail, there is no cohomology sheaf
below $-1$, and compact support forces the vertical restrictions to
vanish. One common scalar then specifies the section.

Choose generators on both sides. As in Lemma~\ref{lem:sections}, both
are nonzero on every horizontal component. Scale the isomorphisms on
the disjoint node neighbourhoods and on the disjoint middle annuli
to match those generators. This makes them agree on their overlaps
since the two complexes there are constant lines shifted by one.
Mayer--Vietoris for derived Hom \cite[Tag 08BW]{Stacks} gives a global
map, necessarily an isomorphism. With the local maps fixed the lift is
unique since the negative first Hom on the overlaps is zero. For the
assertion about all normalized choices use Section~\ref{sec:marks}.
\end{proof}

\subsection{A compact pair with sixteen additional exits}

Place all marks strictly inside the truncation and take a small closed
base disc around each mark, disjoint from the others, the nodes and
the outer circles. We work on a slightly extended chart. On a smooth
branch write $u=\operatorname{Re}(v_1v_2)$, with transverse pair
$(w,p)$ on a horizontal branch or $(x,py)$ on a vertical one.
Choose a smooth nonnegative function $\rho$ whose zero set is the
critical set. Near a node take
\[
 \rho=|xy|^2+|px|^2+|py|^2 .
\]
Away from nodes use positive definite transverse squared norms,
joined by a partition of unity. Use product choices over slightly
larger mark discs and near the outer circles.

There is a vector field $R_0$ off the critical set satisfying
\begin{equation}\label{eq:euler}
 R_0\rho>0,\qquad R_0u=a u,\quad a>0,
\end{equation}
tangent to all the prescribed base boundaries. At the node use the real
Euler field, giving degrees four and three. On the regular part use
the transverse Euler field, giving degree two for $u$. While the node
formula for $\rho$ still holds, interpolate the two fields on compact
annuli. The transverse derivative of $\rho$ is positive along the
transverse Euler field close to the axis, off it, by positivity of its
transverse quadratic part. The same argument permits changing $\rho$
after the interpolation. Near the marked discs and outer circles only
the transverse field is used.

Truncate at the outer circles. Take a relatively compact preliminary
neighbourhood whose remaining artificial frontier misses the critical
set, then take $e>0$ below the minimum of $\rho$ on that frontier.
By~\eqref{eq:euler}, $d\rho,du$ are independent on $\rho=e,u=0$.
Indeed $du\ne0$ there. This persists for $|u|\le\delta$ for small
$\delta>0$, also on each of the prescribed base boundaries. Put
\[
 P_0=\{\rho\le e,\ |u|\le\delta\},\qquad
 L=P_0\cap\{u=-\delta\}.
\]
Write $B_D$ for the union of the full blocks over the closed mark
discs in $P_0$. Set $P_D=P_0\setminus\operatorname{int}_{P_0}B_D$
and $P_D^-=P_D\cap(L\cup B_D)$.

\begin{prop}\label{prop:pair}
For all sufficiently small $e$, and then all sufficiently small
$\delta$ depending on $e$, there are isomorphisms
\[
 \HH^j(X,D;\PP)\simeq H^{j+3}(P_0,L\cup B_D;\C)
             \simeq H^{j+3}(P_D,P_D^-;\C).
\]
\end{prop}
\begin{proof}
The outer ends are products with a half-open interval, with locally
constant coefficients. Restriction to the truncated core thus computes
the same groups. For an open neighbourhood $O$ of the core, the sections
with support in $\{u\ge0\}$ are represented by
$C^\bullet(O,O\cap\{u<0\})$. This uses the support triangle
\cite[Tag 0G71]{Stacks} and the comparison with singular cochains on
locally contractible opens \cite[Theorem 1.2]{Petersen}.
On passing to the filtered colimit over $O$ one obtains the sections
of the restricted support complex, before the shift. Here we use
compactness in a Hausdorff ambient space \cite[Tag 09V3]{Stacks},
applied to a bounded complex by truncation. The same statement at each
mark uses smaller open sets $O_d\subset O$ about $d\in D$. Hence
Proposition~\ref{prop:half} identifies the desired complex, before
the shift, with the filtered colimit of
\[
 \fib\left(C^\bullet(O,O\cap\{u<0\})\longrightarrow
       \bigoplus_{d\in D} C^\bullet(O_d,O_d\cap\{u<0\})\right).
\]

To compute this colimit, first use the closed tubes $\rho\le e$ and
their marked blocks without the bounds on $u$. The flow of
$-R_0/(R_0\rho)$ between any two small positive levels retracts one
tube to the other preserving the sign of $u$. The outer cuts may be
extended slightly and then retracted in product collars. The marked
base discs can shrink independently in product coordinates. Thus
slightly larger open tubes give cofinal neighbourhoods and their
comparisons with the closed tubes are homotopy equivalences of pairs.
The restrictions to the marked blocks commute with these operations.

Next retract $u>\delta$ to the upper level by $-R_0$, which decreases
$\rho$. In the band $-\delta\le u<0$ choose a vector field tangent to
the sides and base boundaries with $du$ equal to $-1$ on it. Such
fields exist by the independence of the boundary covectors and patch
by convex combinations. Every starting negative level reaches
$-\delta$ through a compact band away from zero. This replaces the
negative subspace by $u\le-\delta$ without changing relative cohomology.
Cutting away $u<-\delta$ now gives the pair $(P_0,L)$ by excision
with a collar of the lower level. The same operations apply on the
marked blocks. In the triple with $L\subset L\cup B_D\subset P_0$,
the middle restriction term is computed by $(B_D,L\cap B_D)$ since
the faces are collared. The fibre therefore computes the first relative
group in the assertion. Excision over the interiors of the discs,
again using collars, gives the second.
\end{proof}

\section{Local gradient trajectories}\label{sec:morse}

\subsection{The normal determinant}

Use the metric connection of Corollary~\ref{cor:tube}. On a path in
the compact chart set
\[
 D_\pm=\pm\nabla_t+A_{y(t)},\qquad
 \mathcal W=H_t^1L^2(S)\cap L_t^2 H^1(S)
\]
on sections of the pulled-back normal bundle. The time derivative
is covariant. On a circle use the bundle identification at the ends.
On the line assume smooth paths constant off a compact interval or
converging in $C^1$ to constants at both ends.

\begin{lem}\label{lem:normal}
The operators $D_\pm:\mathcal W\to L^2$ are Fredholm and invertible
for sufficiently small $\sup|\dot y|$. Slowing the paths gives an
orientation of their real determinant lines, continuous in compact
smooth families with uniform tail convergence.
\end{lem}
\begin{proof}
Self-adjointness and integration by parts give
\begin{equation}\label{eq:slow}
 \|D_\pm n\|^2=\|\nabla_t n\|^2+\|An\|^2
       \mp\int\pa n{(\nabla_t A)n}_w\,\dd t .
\end{equation}
The norms incorporate time and the spatial weights. On a circle
the boundary terms agree under the bundle identification, with no
restriction on holonomy. On the line start with compact supports
and pass by density. By~\eqref{eq:skew} and~\eqref{eq:tube} the
absolute value of the integral is at most $C\sup|\dot y|\,\|An\|^2$.

Here are details of the adjoint domain. Freeze in a smooth unitary
trivialization on a short interval. Both $\pm\partial_t+A_0$ are
isomorphisms on the whole line by Fourier transformation, the spectral
theorem and the graph norm bound in~\eqref{eq:skew}. Extend $A(t)-A_0$
by a cutoff, small from $H^1$ to $L^2$. One can use parallel frames on
the short intervals. On either tail use a frame near the limit and
freeze there, retaining a small bounded connection term. The operator
and its formal adjoint on the line remain isomorphisms. If $v\in L^2$
satisfies the weak adjoint equation with $L^2$ right side, localizing
by $\chi$ adds only $\pm\chi'v$ to the localized right side. Solve
this equation by the extended adjoint. The difference from $\chi v$
annihilates the entire image of the extended operator by density and
hence vanishes. A finite cover now gives adjoint domain $\mathcal W$.
The same local estimates leave only an $L^2$ remainder on a compact
time interval, compact by Rellich. This gives closed range and finite
kernel for both operators, and~\eqref{eq:slow} gives invertibility at
small speed.

Slowing by $T\ge1$ and rescaling to the original domain yields the
continuous Fredholm family $\pm T^{-1}\nabla_t+A$. For large $T$ the
line $\det\ker D\otimes(\det\coker D)^\vee$ has its unit orientation.
Transport back along the interval of scales. All sufficiently large
scales give the same result, uniformly on the indicated families.
\end{proof}

\subsection{Entrance and exit conditions}

We record the boundary choices needed to apply finite-dimensional
local Morse homology. Use a smooth positive cometric $G$ with
$G(\dd\rho,\dd u)>0$ where $\rho=e,u=0$. The two independent
covectors can be assigned a Gram matrix with small positive
off-diagonal entry. This is a convex condition. In the product collars
at the base circles impose it in the transverse factor, keeping the
metric split. Shrink $\delta$ so the inequality holds on the entire
side. Add to $u$ small positive outward radial slopes at the outer
cuts and in the radii measured from the mark centres at the inner
circles, using cutoffs in the collars. Thus descent points inward on
the outer cuts, $\rho=e$ and $u=\delta$, and outward on the marked
circles and $u=-\delta$.

Round intersections of entrance faces with one another, and likewise
for exit faces. In inward defining coordinates smooth each minimum
by convolution with a small centred nonnegative kernel, using the
original function where the minimum is separated. The partial derivatives
are nonnegative with sum one. This preserves strict signs. Where the
two rounded faces meet, their conormals are independent since they
use disjoint parts of a coordinate system. The pair retains its
homotopy type. Indeed in product collars, increasing all active
coordinates of one sign equally increases either minimum at unit
speed. Interpolation of the two minima thus moves their zero levels by
a collar homeomorphism, preserving the other face. One can patch these
collar directions using the strict positivity of both derivatives.
The rounded faces extend across the common edge as transverse
hypersurfaces. We keep the notation $(P_D,P_D^-)$ for the resulting
isolating block and exit set in the sense of \cite[Definition 2.1]{RV}.

Extend the function to be constant outside a larger compact set.
By \cite[Proposition 3.9]{RV} take a smooth locally Morse--Smale
function $g=u+k$ within the strict margins, with $k$ as small in
$C^2(P_D)$ as desired. We may cut off the change outside a slightly
larger neighbourhood so the flow is complete. For clarity, the
comparison with relative homology uses the following isolated
homotopy. Put $X_0=-G\,\dd g$, using $G$ also for the map to tangent
vectors. Take a smooth Lyapunov function $f$ constant on the maximal
invariant set in the block, with $\dd f(X_0)<0$ elsewhere in the
block \cite[Proposition 2.6]{RV}. For $f_a=(1-a)g+af$, $0\le a\le1$,
we have $\dd f_a(X_0)<0$ in a boundary collar. Make
$\R X_0\oplus\ker\dd f_a$ orthogonal there, give $X_0$ squared
length $-\dd f_a(X_0)$ and retain the original metric on the kernel.
This recovers the starting metric at $a=0$. Extend by interpolation
into the interior. The descending field is unchanged at the boundary,
so isolation persists. By \cite[Definitions 3.7 and 5.1, Theorems 4.4 and
7.1]{RV} the local Morse complex of $g$ computes
$H_*(P_D,P_D^-;\C)$ after extension of scalars.

\begin{proof}[Proof of Theorem~\ref{thm:count}]
Use the vertical metric of Corollary~\ref{cor:tube} and the base
cometric $\eps G$. In the tube the perturbed potential is
$g+\mathcal B$. All stationary points have $n=0$ by~\eqref{eq:tube}.
Along any smooth descending trajectory there,
\begin{align*}
 \frac{\dd\mathcal B}{\dd t}
 &= -\|\grad_V\mathcal B\|_w^2-\eps|\dd_H\mathcal B|_G^2
              -\eps G(\dd_H\mathcal B,\dd g)\\
 &\le -(c_0^2-\eps C\|\dd g\|_\infty)\|n\|_{H^1}^2 .
\end{align*}
Choose $\eps>0$ small. At both limits $\mathcal B=0$, so every
connecting trajectory has $n=0$. Conversely, each local Morse
trajectory lifts uniquely there after a constant time change.
This argument concerns the two-ended equation and requires no
infinite-dimensional initial value flow.

The first jet of $\mathcal B$ vanishes on the zero section, so the
mixed Hessian vanishes there. In the connection splitting the base
velocity correction is quadratic in $n$ and the normal linearization
is $\nabla_t+A$. The latter is invertible by Lemma~\ref{lem:normal}
since $|\dot y|\le C\eps$ and the Morse trajectories converge in
$C^1$. Orient using the unstable manifolds on the base and the unit
of the normal determinant. All trajectory spaces, their translations,
breaking and gluing in the zero section are the finite-dimensional
ones. Strict face signs exclude a complete limiting trajectory touching
the boundary. Thus oriented counts give exactly the local Morse
differential of \cite[\S4.1]{RV}. Dualizing over $\C$ and shifting
by three proves~\eqref{eq:local} by Proposition~\ref{prop:pair}.
For the dimensions, the marked stalks contribute only in degree
$-1$. The restriction in that degree is injective by
Lemma~\ref{lem:sections}. Theorem~\ref{thm:marks} gives degree zero,
and the remaining groups follow from \cite[Proposition 9.6]{II}.
\end{proof}

\section{A sharp estimate outside the truncation}\label{sec:exterior}

\subsection{Compactness of nearly anti-self-dual connections}

\begin{lem}\label{lem:asd}
Every sequence of smooth determinant-fixed connections with
$\|F_{a_j}^+\|_2\to0$ has a subsequence converging strongly in $H^1$
modulo gauge to a smooth ASD connection $a_0$. One can impose
$d_{a_0}^*(a_j-a_0)=0$ in these gauges.
\end{lem}
\begin{proof}
By~\eqref{eq:charge} and Chern--Weil theory the trace-free curvature satisfies
\begin{equation}\label{eq:cw}
 \|F^0_a\|_2^2=8\pi^2+2\|F_a^+\|_2^2 .
\end{equation}
Pass to a weak limit of the curvature energy measures. Off the finite
set of atoms above a fixed small threshold take balls with small
curvature integral. Work on the trace-free part in determinant frames.
Use the local Coulomb gauge theorem \cite[Theorem 2.1]{UhGauge} in
the metric version \cite[Theorems B and 6.3]{Wehrheim}, with dimension
four and exponents $q=2$, $p=3$. Rescaling makes the metric close to
Euclidean in $C^2$. Each input is smooth and only the uniform critical
estimate is used. The local connection forms have bounded $H^1$ norm
and arbitrarily small $L^4$ norm for a sufficiently small initial
threshold. Divergence is for the same background metric throughout.

A weak limit solves the ASD equation since products converge strongly
in $L^q$ for $q<2$. Apply the interior estimate for $d^*\oplus d^+$
to a cutoff times the difference. The quadratic difference is bounded
in $L^2$ by the sum of the two small $L^4$ norms times the $L^4$ norm
of the cutoff difference. After absorption, the remaining terms tend
to zero by the curvature hypothesis and strong $L^2$ convergence.
This proves strong interior $H^1$ convergence. The weak limit is smooth.
For instance, in the cutoff equation write one factor of the quadratic
term as a small $L^4$ coefficient. A local parametrix gains one
derivative. The coefficient term composed with this estimate has
small norm on $W^{1,q}$ for $q=2,3$ by Sobolev embedding, and the
cutoff error is in $L^3$. Inverting by a series in both spaces gives
$W^{1,3}$ on smaller balls, after which ordinary elliptic bootstrap
applies.

We detail the bundle comparison because $W^{2,2}$ alone need not
control transition functions uniformly. The smooth unitary transitions
$g_j$ solve $\dd g_j=g_j a_j'-a_j g_j$ and have bounded first
derivatives in $L^4$. Taking the divergence leaves products of
$\dd g_j$ with small connection forms, apart from smooth determinant
coefficients. Apply the $W^{2,q}$ estimate, $q=5/2$, to an interior
cutoff times $g_j$. Products of the small $L^4$ coefficients with
$\dd(\chi g_j)$ in $L^{4q/(4-q)}$ are absorbed, while the other terms
are bounded by unitarity and the first derivative bound. This gives
uniform interior H\"older bounds. Pass to uniformly convergent
transitions on smaller overlaps. Their first-order equation first
gives strong $L^4$ convergence of first derivatives and then strong
$W^{2,2}$ convergence. The limiting transitions are smooth. An
exhaustion gives the limit away from the finite set.

The finite-energy ASD limit extends over the punctures by removability
\cite[Theorem 4.1]{UhRemove}, in the curved version of
\cite[Theorem D.1]{FU}. Locally apply it to the trace-free part on
the punctured ball and restore the smooth determinant connection.
Any positive loss of energy would give
$0\le\kappa_\infty<1$. But $\kappa_\infty=c_{2,\infty}+3$ is integral,
so the limit would be projectively flat. A representation of
$\pi_1(S)=\Z/2$ in $\mathrm{SO}(3)$ fixes a nonzero vector. The
resulting parallel trace-free endomorphism splits off an eigenline,
of numerical class $c/2$ by projective flatness. Its square would
be $-3$, impossible by the evenness of the Enriques lattice
(equivalently, by Riemann--Roch since $K_S$ is torsion). Thus there
are no concentration atoms.

Repeat the local construction on a finite cover of all of $S$. Average
the local identifications by a partition of unity. In chart $\alpha$
the matrix is $\sum_\beta\chi_\beta g_{\alpha\beta,j}g_{\beta\alpha,\infty}$.
It tends to the identity uniformly and in $W^{2,2}$. Polar decomposition
followed by the determinant correction using the square root near one
gives global bundle identifications with the same convergence by the
$L^4$ derivative bounds. In these identifications we have strong
$H^1$ convergence. Apply \cite[Theorem 14]{FM} relative to the limit
with $d=4,p=2,q=3$. Each input is smooth and the required difference
is small in $H^1$. For a unitary Coulomb correction the logarithmic
derivative of its determinant is closed and coclosed, hence zero
since $b_1(S)=0$. A scalar corrects the constant determinant.
\end{proof}

\subsection{Quadratic cancellation in the radial direction}

Set $U_B=(0,B/r)$ for $r>0$ and $P=\grad_w\mathcal L$. The connection
part of $P$ is zero and its field part is $2\phi'(|B|)B/(V|B|)$, extended
smoothly at zero. All positive-order derivatives of the fibre
density of $\mathcal L$ are bounded.

\begin{lem}\label{lem:cancel}
For any $r_0>0$, uniformly on $r\ge r_0$,
\begin{equation}\label{eq:cross}
 |\dd\FF[U_B]|+|\pa{\grad_w\FF}{P}_w|
       +\big|\|P\|_w^2-p_0(r)^2\big|\le C_{r_0} b_0^2 .
\end{equation}
Also $|\theta(B)-\theta_0(r)|\le C_{r_0} b_0$ there.
\end{lem}
\begin{proof}
It suffices to work along arbitrary sequences with $b_0\to0$,
since $P$ and $p_0$ are bounded. By~\eqref{eq:weit} and
Lemma~\ref{lem:asd} write $a=a_0+\alpha$ with
$d_{a_0}^*\alpha=0$ and $\alpha\to0$ in $H^1$ after passing to
a subsequence. Then
\[
 \|B/r\|_{H^1(a_0)}\le C(1+b_0/r)+C\|\alpha\|_4\|B/r\|_{H^1(a_0)} .
\]
Absorb the last term. The covariant derivatives of $B/r$ relative
to $a_0$ tend to zero in $L^2$. Hence the limit is parallel of norm
one, and $a_0$ is one of the eight connections of
Section~\ref{sec:stationary}. In particular all subsequent constants
can be taken uniform.

Write $B=D_0+w$ by orthogonal projection onto the $a_0$-parallel
sections, with $\|D_0\|_2/r\to1$. The terms $\nabla_{a_0}w$ and
$[\alpha,D_0]$ are orthogonal by the Coulomb condition and parallelism.
Using the spectral gap on the orthogonal complement and absorbing
$C\|\alpha\|_4\|w\|_{H^1}$ in~\eqref{eq:weit} gives
\begin{equation}\label{eq:proj}
 \|w\|_{H^1}+\|[\alpha,D_0]\|_2\le C b_0,\qquad
 \|B-D_*\|_2\le C b_0,\quad D_*=rD_0/\|D_0\|_2 .
\end{equation}
On the cover let $\alpha_\perp$ denote the component perpendicular to
the real diagonal line. Bracketing with a unit generator is bounded
below on this plane. Since $|D_0|=\|D_0\|_2/\sqrt V$ everywhere,
$\|\alpha_\perp\|_2\le C b_0/r$.

Pair $F_a^+$ with $D_*/r$. The linear term integrates to zero by
parallelism and the quadratic term uses two perpendicular components,
giving $O(b_0^2/r^2)$. In the pairing with $Q(B)$, symmetry of the
polarized trilinear form and $Q(D_0)=0$ leave only a term with two
factors $w$, of order $O(b_0^2)$. Replacing $D_*/r$ by $B/r$ costs
$O(b_0^2/r)$ in the derivative by~\eqref{eq:proj}. The same tests give
the second bound since $P(D_*)$ is a bounded multiple of $(0,D_*/r)$
and $P$ is Lipschitz in $L^2$.

Finally expand the density $2\phi'(|B|)^2/V^2$ of $\|P\|_w^2$ at
$D_*$. Its Hessian is bounded. Its derivative there is a scalar
multiple of $D_*$ with bounded spatially constant coefficient.
The integrated first variation is quadratic since
$\pa{D_*}{B-D_*}=-\|B-D_*\|_2^2/2$. The integral at $D_*$ is
$p_0(r)^2$. The Lipschitz estimate for $\theta$ proves the last claim.
The subsequence argument gives uniform bounds, since a sequence
violating them with unbounded ratios could have no such subsequence.
\end{proof}

\begin{proof}[Proof of the exterior assertion of Theorem~\ref{thm:ends}]
If $r\ge R$ and $b_0$ is sufficiently small, then
$\theta(B)>\theta_*$ by Lemma~\ref{lem:cancel}. Thus $k_\lambda$
vanishes in a neighbourhood. Expand $\|\grad_w\FF+\lambda P\|_w^2$
and apply~\eqref{eq:cross}. Above this fixed threshold the bounded
perturbation gradient costs at most $C\lambda b_0$ in the lower
bound, and $\lambda^2p_0(r)^2$ is bounded by $C\lambda^2 b_0^2$.
This proves~\eqref{eq:sharp}. On every parallel axis the equality
$\theta(B)=\theta_0(r)$ holds and $b_0=0$. Conversely strict
positivity of $1-C\lambda$ forces every minimizer to have $b_0=0$.
\end{proof}

\begin{example}\label{ex:saturate}
Replace $\phi(t)$ by $\phi_{\rm sat}(t)=t^4/(1+t^4)$. On a parallel
axis in $r\ge R$ the equation reduces to
$\dot r=-2\lambda\phi_{\rm sat}'(r/\sqrt V)/\sqrt V$.
Its backward half-line goes to infinity in infinite time with finite
energy, equal to the bounded action drop. Thus even on this example a
saturating density permits escape at one end.
\end{example}

\section{Finite-energy ends}\label{sec:strip}

We spell out the spatial condition on the lower-order term
$U=-2\sqrt2\,\grad_w(\lambda(t)\mathcal L+k_t)$. This is the error
after the fixed time change which makes the unperturbed velocity
$(d_a^*B,2(F_a^+-Q(B)))$. In local unitary gauges on any fixed finite cover
by spatial balls with slightly larger balls, assume that whenever the
local coefficients of $a,B$ are bounded in $L^\infty$, one has
\begin{equation}\label{eq:tame}
 \|\nabla_a^j U\|_{L^2(S)}
 \le C_j\left(1+\sum_\alpha\|(a,B)_\alpha\|_{H^j}\right)
 \qquad(j\ge1).
\end{equation}
The norms on the right use the larger balls. Constants may depend
on the cover and the given supremum bound, uniformly in the data.
We assume smooth gradients on smooth fields, continuous in the
smooth topology, and use \eqref{eq:variation} for the pointwise bound.
For fibrewise smooth functions with bounded derivatives these estimates
follow from product interpolation. Section~\ref{sec:observations}
gives nonlocal examples. No time derivatives of the perturbation
gradient occur in the slice estimates.

On an autonomous tail, $|\dot r|\le\sqrt2\|v\|_w$. Since
$\phi'(t)=t^3/(1+t^4)^{3/4}$ increases on the positive axis,
\eqref{eq:sharp} forces arbitrarily late visits to $r\le R$ in
the direction of the end. Up to the next such visit,
$\|v\|_w^2\ge\lambda\phi'(r/\sqrt V)|\dot r|/\sqrt V$ on the
exterior. Hence for either tail starting at $t$,
\begin{equation}\label{eq:tail}
 \mathcal E(\text{tail from }t)\ge
 \lambda\,[\phi(r(t)/\sqrt V)-\phi(R/\sqrt V)]_+ ,
\end{equation}
where $[x]_+=\max(x,0)$. Eventually $r\le R+1$. The entry time
can depend on $\lambda$. Indeed, taking $\lambda(t)=\lambda_*/(1-t)$
on the negative half-line and $k_t=0$ allows logarithmic escape
on a parallel axis with square-integrable speed. This follows by
integrating the radial equation of Example~\ref{ex:saturate} with
$\phi$ in place of $\phi_{\rm sat}$.

\subsection{From one slice to all small scales}

\begin{prop}\label{prop:strip}
In the rescaled time on $[-4,4]\times S$, suppose one slice has
$r\le R_1$. For $\eta$ and $\|v\|_{L^2}$ sufficiently small depending
on $R_1$ and the uniform bounds, all slices on $[-1,1]$ have uniform
local spatial $H^{m+1/2}$ bounds in gauges and are precompact modulo
gauge in $H^m$. The same thresholds work for every fixed higher order.
\end{prop}
\begin{proof}
Use the new time and velocity throughout the proof. All energy norms
change by fixed factors. Cauchy--Schwarz bounds $r$ throughout the strip.
There is $\tau\in[-1,1]$ with $\|v(\tau)\|_w\le C\|v\|_{L^2}$, so
\[
 \|F_{a(\tau)}^+\|_2\le C(\|v\|_{L^2}+\eta)
\]
by~\eqref{eq:weit}. For any $\gamma>0$ there are $d_0,\rho_0>0$
such that $\|F_a^+\|_2\le d_0$ implies
$\sup_x\int_{B_{2\rho}(x)}|F_a|^2\le\gamma$ for $0<\rho\le\rho_0$.
Otherwise a sequence contradicts strong $H^1$ compactness in
Lemma~\ref{lem:asd}. The determinant contribution is fixed and smooth.

Write $v=(d_a^*B,2(F_a^+-Q(B)))+U$. Differentiating the second
equation covariantly, using Bianchi and~\eqref{eq:bochner}, gives
\begin{equation}\label{eq:second}
 (-\nabla_t^2+\nabla_a^*\nabla_a)B+4(dQ)_B Q(B)
     =-2d_a^+U_1-\nabla_t U_2+2(dQ)_B U_2 .
\end{equation}
Let $w=(1+|B|^2)^{1/2}$. Test with $\zeta^2 w^{q-2}B$ for
$q\ge2$ and an interior cutoff $\zeta$. Integration by parts removes
all derivatives of $U$. The cubic term pairs to
$8\zeta^2w^{q-2}|Q(B)|^2$ and the derivative of the weight contributes
a nonnegative square on the left. Estimating the remaining products
by Young's inequality and the uniform bound on $U$ gives
\[
 \int\zeta^2w^{q-2}|\nabla B|^2
       \le C q^2\int(|\dd\zeta|^2+\zeta^2)w^q ,
\]
with full space-time derivative $\nabla$. The five-dimensional
Sobolev estimate for $\zeta w^{q/2}$ on nested strips with successive
width losses $2^{-j-1}$ bounds the next norm at $(5/3)q$ by
$(C4^j q^4)^{1/q}$ times the current one. Starting with $q=2$ the
product converges. Thus $B$ is bounded on $[-3,3]\times S$.
Using $q=2$ on balls of radius $2l$ and the two velocity equations
now gives, for small interior balls,
\begin{equation}\label{eq:defect}
 \int_{\mathbb B_l}(|F_{tS}|^2+2|F_a^+|^2)\le C l^3,
 \qquad F_{tS}=\iota_{\partial_t}F .
\end{equation}

Put $\Theta=\tr(F\wedge F)$ and
$e_z(l)=\int_{\mathbb B_l(z)}|F|^2$, using $z$ here for a space-time
centre. For the product orientation,
\[
 |F|^2\,\dd t\wedge\dd V
 =\dd t\wedge\Theta+(|F_{tS}|^2+2|F_a^+|^2)\,\dd t\wedge\dd V .
\]
Since $\dd\Theta=0$, Stokes' theorem applied to $(t-t_z)\Theta$
bounds the first integral over the ball by $l e_z'(l)$, using
the tangential curvature square on its boundary. Therefore
$(e_z(l)/l)'\ge-Cl$.

Fix a spatial cutoff $\chi$, one on $B_\rho$ and zero outside
$B_{2\rho}$, with derivative bounded by $C/\rho$.
By~\eqref{eq:cw},~\eqref{eq:weit} and the velocity equation,
$\int_{-3}^3\|F_a\|_2^2\,\dd t\le C$. Thus the change of
$\int_S\chi\tr(F_a\wedge F_a)$ from time $\tau$ to any time in
$[-3,3]$ is at most $C\|v\|_{L^2}/\rho$ by Bianchi, moving the
spatial derivative onto $\chi$. Its initial absolute value is at
most $\gamma$. Bound the ball integral at $\rho$ by integrating
$\chi|F|^2$ on the enclosing cylinder, then use the displayed
decomposition and~\eqref{eq:defect} on a ball containing that
cylinder. Integration of the differential inequality yields
\begin{equation}\label{eq:morrey}
 \sup_{\substack{z\in[-2,2]\times S\\0<l\le\rho}}e_z(l)/l
 \le C\big(\gamma+\rho^2+\|v\|_{L^2}/\rho\big).
\end{equation}
Choose $\gamma$, then a fixed small $\rho$, then the parameter and
velocity thresholds. The right side can be made as small as needed.

\smallskip
\noindent\emph{Space-time gauges.}
On small scaled product cubes use the Euclidean Coulomb gauge of
\cite[Theorem 4.6 and Corollary 3.4]{TT}. The curvature smallness
there is precisely small $\sup l^{-1}\int_{\mathbb B_l}|F|^2$
up to fixed factors, by metric comparison and recentering balls
meeting the cube. The cubes are chosen sufficiently small compared
with $\rho$. The resulting connection form $\mathfrak a$ satisfies
\[
 \sup_l l^{-1}\int_{\mathbb B_l\cap Q_0}|\mathfrak a|^4\le C K_0^4
\]
on the unit cube $Q_0$, uniformly over centres, with $K_0$ arbitrarily
small. Here $K_0$ bounds the square roots of the corresponding
Morrey quantities with integrand
$|\mathfrak a|^2+|\partial\mathfrak a|^2$ from the gauge theorem.
For clarity, extend $f=|\partial\mathfrak a|$ by zero. Dyadic
annuli bound the potential $\int |x-y|^{-4} f(y)\,\dd y$ by
$C(d\,\mathcal Mf(x)+K_0/d)$ for each $d>0$, with $\mathcal M$
the Hardy--Littlewood maximal operator. Optimize in $d$. Splitting
$f$ on twice a ball and its complement, the $L^2$ maximal inequality
and the exterior bound $CK_0/l^2$ give
$\int_{\mathbb B_l}|\mathcal Mf|^2\le CK_0^2 l$ for $l\le1$.
Averaging line segments from $x$ in the cube bounds
$|\mathfrak a(x)|$ by a constant times the potential plus the
$L^1$ norm. This proves the displayed fourth-power estimate.

The two HW rows with Euclidean divergence of $\mathfrak a$ form
a first-order elliptic system in these coordinates. At a flat frozen
point and nonzero time frequency, eliminate the time component
by a symbol gauge transformation. The remaining symbol is imaginary
time frequency minus a spatial self-adjoint symbol for the weighted
metric. At zero time frequency the second row and divergence give
$d^+\oplus d^*$ on the spatial connection, and the first separates
the longitudinal time component from the transverse symbol of
$d^*$ on self-dual forms. Thus the symbol kernel before divergence
consists exactly of gauge vectors, which divergence removes.
Ellipticity persists for the nearby product metric.
The undifferentiated terms are at most quadratic with bounded error.

If distance to the cube boundary times $|\mathfrak a|$ were
unbounded, rescale at a maximum by the reciprocal connection size.
On the unit ball the rescaled connection has size at most two,
and size one at the centre. The field $B$ scales like the connection
and remains bounded, and the error scales by the square of the length.
The first-order interior estimate in $W^{1,p}$ for $p>5$ gives a
uniform H\"older bound there. A fixed positive lower bound for the
fourth-power integral follows, contradicting the chosen smallness,
which is invariant under this scaling. This gives interior supremum
and $W^{1,p}$ bounds on the fixed cubes.

\smallskip
\noindent\emph{Spatial regularity and patching.}
Differentiate the equations $j$ times in spatial coordinates and
apply the first-order interior estimate in $L^2$. Products with
total spatial derivative order at most $j$ cost at most a constant
times one plus the $H_x^j$ norm on larger patches. Indeed use the
supremum bound and interpolation with exponent $2j/i$ on each
factor of positive order $i$. Converting covariant to ordinary
derivatives of the error uses the same estimates, inductively using
\eqref{eq:tame} and interpolation on lower derivatives of the bounded
error. Commutators with principal coefficients involve at most
$\partial_t\partial_x^{j-1}$ besides spatial derivatives of order
at most $j$. Sum over a finite spatial cover at each step, taking
nested smaller patches still covering $S$ and smaller time intervals.
This gives $L_t^2H_x^{m+1}\cap H_t^1H_x^m$ on an interior strip
containing $[-1,1]\times S$. The trace estimate gives the asserted
$H^{m+1/2}$ bound, including for the time component.

On each slice restore the prescribed determinant frames by integrating
the trace connection difference locally and using a square root of
the phase. The first-order transition equations then bound the
transitions in $H^{m+3/2}$. From any sequence extract uniformly
converging transitions. Compare to a fixed sufficiently late smooth
member by the partition and polar decomposition of
Lemma~\ref{lem:asd}. This gives bounded global representatives.
Rellich proves precompactness. The choice of the initial smallness
thresholds preceded the higher derivative estimates.
\end{proof}

\subsection{Identification of the limiting slices}\label{sec:limits}

\begin{proof}[Proof of the end assertion of Theorem~\ref{thm:ends}]
Translate the strip to arbitrary times tending to the given end.
By~\eqref{eq:tail} and finite energy, Proposition~\ref{prop:strip}
applies with $R_1=R+1$. On each central interval choose a time with
speed tending to zero. After extraction the slices there converge
smoothly modulo gauge. Continuity of the autonomous gradient makes
the limit stationary. Parallel transport in time identifies these
slices with the central ones up to an error tending to zero in $L^2$
by Cauchy--Schwarz. This suffices even when the two sequences use
different converging gauges. Indeed their identifying unitary matrices
satisfy the first-order transition equation with an $o(1)$ error in
$L^2$. They are bounded in $H^1$ and converge along a subsequence
strongly in $L^2$. The limit satisfies the exact equation, is smooth
by that equation and identifies the two limiting fields, including $B$.
Thus all cluster points are stationary. The nested intersection of
the compact connected tail closures in the quotient is connected.
For isolated stationary points it is a singleton, proving convergence.
\end{proof}

\section{Stationary points and continuation}\label{sec:continuation}

\subsection{Capture and separating perturbations}\label{sec:observations}

For autonomous data satisfying~\eqref{eq:pert} and~\eqref{eq:tame},
all stationary points have $r<R$ by~\eqref{eq:sharp}. Apply
Proposition~\ref{prop:strip} to constant lines. For each sufficiently
small fixed scale the stationary set is compact. As the scale tends
to zero, every subsequential limit belongs to $C_R$ by~\eqref{eq:weit}.
In particular all stationary points eventually lie in the irreducible
quotient. Their critical values are $O(\lambda)$ uniformly, since
$b_0=O(\lambda)$, $r<R$, and both curvature terms paired with $B$
in~\eqref{eq:potential} are $O(\lambda)$ in $L^2$.

Choose two disjoint closed intervals $I_T,I_+$ of positive width,
centred at $0<r_T<r_+<R$ respectively, with $I_T$ below $I_+$,
$\min I_T>0$ and $\theta_0(\max I_+)<\theta_*$. Require, along
every parallel axis,
\begin{equation}\label{eq:signs}
 \dd(\lambda\mathcal L+k_\lambda)[U_B]\begin{cases}
 \le -c_1\lambda & r\in I_T,\\
 \ge c_1\lambda & \min I_+\le r\le R
 \end{cases}
\end{equation}
for some $c_1>0$. Impose the inequalities on slightly enlarged
intervals, extending the upper end past $R$. Require equicontinuity
of $\lambda^{-1}\grad_w k_\lambda$ into $L^2$ at these compact
axis segments in smooth local gauges. Then for small scales there
are no stationary points in the two indicated ranges, or even in
a fixed smaller enlargement. Indeed a contrary sequence converges
modulo gauge to such an axis point. The signs persist with half the
margin, whereas $|\dd\FF[U_B]|\le C b_0^2=O(\lambda^2)$ by
Lemma~\ref{lem:cancel}.

At an irreducible stationary point nondegeneracy means that in a
smooth local slice the restricted gradient is $C^1$ from $H^m$ to
$H^{m-1}$ and its derivative is an isomorphism.

\begin{prop}\label{prop:regular}
There are autonomous data of this kind with all stationary points
nondegenerate on the quotient, for every sufficiently small positive
scale. The perturbations can be chosen from a fixed finite-dimensional
space with coefficients bounded by a constant times $\lambda$.
\end{prop}
\begin{proof}
Start with $k_\lambda=\lambda\psi(\theta)$ for a smooth function
supported in $(0,\theta_*)$. Along a parallel axis the two potentials
are $\phi(r/\sqrt V)$ and $\psi(\theta_0(r))$. Since $\theta_0'>0$
there, choose $\psi'$ sufficiently negative on the first band and
return $\psi$ to zero before the second band. The second inequality
then follows from positivity of $\phi'$. Leave room in both inequalities
for small changes.

We construct bounded gauge-invariant functions whose differentials
detect the kernel of the unperturbed quotient Hessian at any chosen
point of $C_{\min I_+}$. At a base point in $S$ choose a frame.
Form tuples of holonomies of based loops and matrices obtained by
transporting back a component of
\[
 T(B(x))=B(x)/\sqrt{1+|B(x)|^2}
\]
along a path from the base point to $x$. Take real smooth functions
of the tuples invariant under simultaneous conjugation. Their
derivatives can be taken bounded on a neighbourhood of all possible
values. A finite initial tuple has scalar centralizer, since the
intersection for all matrices is the stabilizer at the base point
and the commutation equations are linear in a finite-dimensional
space. Conjugation modulo the centre is free there. An ordinary
normal slice to this compact group orbit with a cutoff supplies
invariant functions detecting every transverse variation.

If all such differentials vanish on a smooth variation, subtract the
unique trace-free infinitesimal conjugation on the initial tuple,
realized by an infinitesimal gauge. Adding one matrix at a time shows
that all individual variations now vanish. In particular the variation
of open path transport times its inverse depends only on the endpoint,
by comparing two paths using a loop. It is smooth by using smooth
local path families and trace-free since the determinant is fixed.
The infinitesimal transport equation thus recovers the connection
variation as an infinitesimal gauge. After subtracting it, injectivity
of $\dd T$ kills the remaining field variation. This proves separation
on the quotient. Finitely many functions suffice on its finite-dimensional
smooth Hessian kernel by Section~\ref{sec:stationary}.

To obtain bounded spatial gradients, move all paths of one tuple together
by $\gamma_y(t)=\exp_{\gamma(t)}(e_t y)$ with $y$ in a small four-ball.
Use smooth oriented orthonormal frames along each path with matching
frames at common endpoints, possible by connectedness of $\mathrm{SO}(4)$.
Use smooth component frames at moving insertions. Average with a
compactly supported smooth probability density in $y$. For each fixed
path time, $y\mapsto\gamma_y(t)$ is an embedding with Jacobian bounded
above and below uniformly. As the averaging radius tends to zero
the differentials on the chosen smooth kernel converge to the original
ones. Fix a small radius retaining full rank. Multiply by a smooth
cutoff in $\theta$ equal to one near $C_{\min I_+}$ and zero before
$\theta_*$. Denote these observations by $J_j$.

For precision we verify the estimates on these functions. In the first
variation, insert a connection variation once in the path transport
integral, or a field variation through $\dd T$ at an endpoint.
Change variables from $y$ to the insertion point. Unitarity, compact
support of the density, the Jacobian bounds and bounded fibre
derivatives give a pointwise bounded gradient. Two insertions and
Cauchy--Schwarz in the same $y$ give a second variation bounded by
$C\|\xi\|_2\|\zeta\|_2$ on variations $\xi,\zeta$. In fixed charts
the path equation is a linear ordinary differential equation in
the Banach algebra $H^m$ of the parameter ball, after subdivision
and smooth frame changes. Pullback at each time and the inverse
change at the insertion are bounded in $H^m$. Integration therefore
gives a smooth gradient map $H^m\to H^m$, also at every higher order.

A covariant derivative in the moving parameter inserts curvature
$F_a(\partial_y\gamma,\partial_t\gamma)$ into transport. This follows
by commuting derivatives in the transport equation. Endpoint terms
cancel in contractions and by simultaneous conjugation invariance.
In the $j$-th derivative the factors $\nabla_a^i F_a$ and
$\nabla_a^i B$ have respective weights $i+1$ and $i$, of total at
most $j$. Other transport and smooth geometric factors are bounded.
In bounded local gauges expand the positive-weight factors in ordinary
derivatives. For weight $d>0$ use exponent $2j/d$ in the common
variable $y$ and change variables separately at each insertion.
Spatial interpolation costs at most power $d/j$ of one plus the
$H^j$ norm. Summing over the finite charts and integrating the
path parameters proves~\eqref{eq:tame}. The cutoff in $\theta$ adds
only bounded scalar coefficients and local fibre terms.

Finally add $\sum_j \rho_j J_j$ with independent real parameters.
In a fixed local slice use the gradient paired against that slice.
At the unperturbed centre the field derivative is Fredholm of index
zero from $H^m$ to $H^{m-1}$ with cokernel represented by its smooth
kernel, by elliptic regularity for the augmented operator in the proof of
Theorem~\ref{thm:chart}.
The parameter columns make the combined derivative onto. Surjectivity
persists in an open neighbourhood. Compactness gives a finite set
of slices and a common finite list of columns. Take $|\rho|<a\lambda$
for a fixed sufficiently small $a>0$. The preceding sign exclusion
and capture put all stationary points in these slices, uniformly for
these coefficients. Zeros of the restricted differential are stationary
by the slice splitting and invariance. They are smooth by elliptic
bootstrap with the slice row and the order-preserving perturbation.
For fixed small $\lambda$ the universal zero set in the slices is
a finite-dimensional manifold locally. Sard's theorem applied to
projection onto the coefficient ball in each slice gives common
regular values. At each such value the field derivative is surjective
and hence invertible by index zero. Compactness makes the stationary
set finite.
\end{proof}

\subsection{Different scales and radial crossing}

\begin{proof}[Proof of the whole-line assertion of Theorem~\ref{thm:ends}]
Use the original time. By the end assertion and capture all cluster
points at both ends have $r<R$. By precompactness this strict
inequality holds on both sufficiently far tails. On $r\ge R$ with $b_0$ sufficiently small,
$\theta>\theta_*$ and $k_t$ vanishes locally. Since
$\dd\mathcal L[U_B]\ge0$, Lemma~\ref{lem:cancel} gives
\[
 \dot r=-2\dd\FF[U_B]-2\lambda(t)\dd\mathcal L[U_B]
       \le C b_0^2\le C'\|v\|_w^2 .
\]
The last bound follows from~\eqref{eq:sharp} for the instantaneous
pure density perturbation, including zero scale. If $b_0$ exceeds
the threshold, the speed is bounded below and
$|\dot r|\le\sqrt2\|v\|_w$ gives the same upper bound. Integrating
from the last crossing of $R$ yields
$\sup r\le R+C\mathcal E(\R)$. This estimate precedes the use of
the energy identity because $\mathcal L$ is unbounded. Indeed,
$0\le\mathcal L\le r/\sqrt V$, so with $F_\pm$ and $z_\pm$ denoting
the autonomous end functionals and any two stationary cluster points,
integrate on intervals exhausting the line whose boundary slices
converge modulo gauge to these points. The integrand involving the
profile has compact time support. Passing to the limit gives
\begin{align*}
 \mathcal E(\R)&=F_-(z_-)-F_+(z_+)
     +\int_\R(\dot\lambda\,\mathcal L+\partial_t k_t)(z(t))\,\dd t\\
 &\le C\eta(1+\mathcal E(\R))
\end{align*}
by~\eqref{eq:variation} and the critical value bounds. Absorption gives
\eqref{eq:whole}. For $\eta\to0$ translate to any chosen slices and
use Proposition~\ref{prop:strip}. The neighbouring low-speed slices
now have unperturbed gradients tending to zero. The identification
in Section~\ref{sec:limits} puts every limit in $C_R$. This proves
the neighbourhood assertion.
\end{proof}

\begin{prop}\label{prop:bands}
Suppose there are a bounded number of autonomous pieces satisfying
both~\eqref{eq:pert} and~\eqref{eq:signs} at their own scales with the same bands, positive scales and uniform
constants and equicontinuity. Suppose the transition windows have
bounded total length. Under the whole-line hypotheses of
Theorem~\ref{thm:ends}, for sufficiently small $\eta$ a trajectory
cannot cross $I_T$ from above to below, or $I_+$ from below to above.
\end{prop}
\begin{proof}
On an autonomous piece of scale $\lambda_i$, the neighbourhood
assertion and equicontinuity give the first sign with half the
margin at all slices with $r\in I_T$. By Lemma~\ref{lem:cancel}
and $b_0\le\|v\|_w+C\lambda_i$,
\[
 \dot r\ge \tfrac12 c_1\lambda_i-C'\|v\|_w^2
\]
after absorbing a quadratic term in $\lambda_i$. On the outer band
the same lower bound holds for $-\dot r$. For a putative reverse
crossing take the last contact with the initial boundary before the
first contact with the other boundary. On that single interval the
total adverse displacement from autonomous pieces is at most
$C\mathcal E(\R)$. The windows contribute at most
$\sqrt{2\mathcal E(\R)\,|\text{windows}|}$ by Cauchy--Schwarz.
Their sum tends to zero, contradicting fixed width.
\end{proof}

Thus no line runs from a stationary point above $r_T$ to one below
$r_T$. A line with both endpoints below cannot traverse the entire
inner band and return. The margins around the bands ensure that
endpoints stay clear of the cuts. In any differential or continuation
map defined by such descending counts the generators above $r_T$
would span a preserved subspace.

\subsection{Broken trajectories for fixed data}

\begin{prop}\label{prop:broken}
In Proposition~\ref{prop:bands} fix a finite list of nondegenerate
autonomous data as constructed in Proposition~\ref{prop:regular}.
Use a fixed finite set of observations and local densities, with
transition profiles in a compact smooth parameter family after
centring each window. Allow arbitrarily long autonomous intervals.
Every sequence of smooth finite-energy whole lines has a subsequence
converging modulo gauge and translations of the pieces to a finite
broken chain, smoothly on compact subintervals of each piece.
The windows are retained, including those with constant limiting fields.
\end{prop}
\begin{proof}
The smallness in~\eqref{eq:whole} supplies uniform interior slice
estimates by Proposition~\ref{prop:strip}, including for the time
component of the space-time connection in local gauges. On a short
interval solve the temporal gauge equation from its centre. The
uniform spatial estimates at every order bound these gauge changes
in each spatial norm. Transitions between temporal gauges are
time independent, so the same patching as for slices applies over
that interval. In temporal gauge the first time derivative is given
by the spatial equation. The finite observations have smooth
order-preserving gradients with bounded derivatives on spatially
bounded sets of every order $j\ge m$, by the parameter-ball transport
equation. Smooth compact profiles have all required time derivative
bounds. Differentiating the equation recursively therefore gives
bounds at every space-time order, using higher spatial orders as
needed. Finite covers and temporal identification on compact intervals,
followed by diagonal extraction, give smooth local limits.

After extraction the order and labels of the autonomous pieces are
fixed. Retain each window centre. Within each autonomous piece mark
crossings of one intermediate level between every two consecutive
distinct critical values of its own functional. Each such level is crossed
at most once since the action is nonincreasing and has strictly
negative derivative on these levels. For an autonomous
whole line with no marks, finite energy and the end assertion imply
constancy. Pass to a subsequence on which all marked separations
either converge to finite limits or tend to infinity. Group the former
and translate each group to bounded times. The local limits have
finite energy and their infinite tails converge by Theorem~\ref{thm:ends}.

If consecutive limiting ends on a long autonomous interval have
different action values, another marked level must occur between
them. If their values agree but their limiting points differ,
choose disjoint small neighbourhoods of the finitely many stationary
points and translate to an intervening time outside them. Such times
can be chosen increasingly far from both groups by convergence on
compact sets and convergence of the limiting tails. The action drop
on the intervening part tends to zero as the two tail cutoffs tend
to infinity. A further local limit is therefore stationary and outside
all the neighbourhoods, a contradiction. The same argument works
at the two original ends after fixing their limiting labels, and
excludes excursions on the remaining necks. This proves the matching
and finiteness assertions.
\end{proof}

The two trajectory results leave a specific comparison open.
Theorem~\ref{thm:count} uses a connection metric and a prescribed exit
set. Proposition~\ref{prop:broken} gives compactness for fixed
original-metric data. Passing between them would require control
along a change of metric, regularity for nonconstant lines and
compatible gluing and orientations, including the relative conditions.
Nondegeneracy in Proposition~\ref{prop:regular} concerns stationary
points only. The determinant argument of Lemma~\ref{lem:normal}
treats the separated normal operator. These distinctions limit the
Floer interpretation of~\eqref{eq:local}.

\clearpage
\section*{Notation and conventions}
\addcontentsline{toc}{section}{Notation and conventions}
\noindent
Indices of components are taken modulo eight. The last column links to
the relevant convention or estimate.

\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.26}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}} l l r@{}}
\toprule
Symbol & Meaning & Location\\
\midrule
$K,\sigma,S,h$ & K3 cover, deck map, Enriques surface, involution & \S\ref{sec:data}\\
$H,L_{\det},c$ & Polarization, determinant line, numerical class & \eqref{eq:data}\\
$M,X$ & Moduli of bundles and of pairs & \S\ref{sec:data}\\
$M_i,L_i,q_i$ & Horizontal curve, multiplier line, attachment point & \S\ref{sec:data}\\
$\PP,\tau$ & Oriented vanishing cycles and normalized monodromy & \S\ref{sec:data}\\
$\mathcal A,\mathfrak n,N_i$ & Endomorphisms, radical and its generators & \eqref{eq:algebra}\\
$\mathsf S$ & Arrow from compact to ordinary sections & \S\ref{sec:marks}\\
$D,H_D$ & Smooth marks and degree-zero relative group & Thm.~\ref{thm:marks}\\
$T_{b_i},T_{d_i}$ & Transport of horizontal and vertical marks & \eqref{eq:motion}\\
$\PP^{\mathrm H},\mathcal N_i$ & Hodge module after the half twist and maps to its Tate twist & \S\ref{sec:hodge}\\
$H_D^{\mathrm H},W_\bullet$ & Relative mixed Hodge structure and weight filtration & \eqref{eq:markedweights}\\
$\mathscr M_\bullet,G_k$ & Monodromy filtration on the coefficients and its graded pieces & \eqref{eq:monfil}\\
\midrule
$a,B,\Phi$ & Unitary connection, self-dual field, $B^{2,0}/\sqrt2$ & \S\ref{sec:gauge}\\
$\FF,Q$ & Unperturbed functional and quadratic term & \eqref{eq:potential}\\
$w,\grad_w$ & Weights $(1,1/2)$ and weighted gradient & \eqref{eq:metric}\\
$\BB^*,\mathcal D_z$ & Irreducible quotient and infinitesimal gauge action & \S\ref{sec:gauge}\\
$r,C_R$ & Unweighted $\|B\|_2$ and critical core $r\le R$ & \S\ref{sec:gauge}\\
$T,s,p$ & Parameter surface, equation of $M$, multiplier & \eqref{eq:plumbing}\\
$W,u,I$ & $ps$, its real part, embedding into the quotient & Thm.~\ref{thm:chart}\\
$N_y,S_y,A_y$ & Normal space, shear and compressed Hessian & \eqref{eq:skew}\\
$\Psi,\mathcal B$ & Tube map and remainder in $\FF\circ\Psi$ & Cor.~\ref{cor:tube}\\
$\mathcal Q$ & Half-space support complex shifted by three & \S\ref{sec:half}\\
$P_D,P_D^-$ & Marked block and exit set & Prop.~\ref{prop:pair}\\
$\mathcal D_{*,D}$ & Local chain complex with fixed marks & \eqref{eq:local}\\
\midrule
$\phi,\mathcal L,\theta$ & Radial density, averaged potential and cutoff variable & \eqref{eq:densities}\\
$F_\lambda,k_\lambda$ & Perturbed functional and bounded perturbation & \eqref{eq:pert}\\
$b_0,p_0(r)$ & Unperturbed gradient norm and minimum per scale & \eqref{eq:sharp}\\
$v,\mathcal E,\eta$ & Covariant speed, energy and upper scale & \S\ref{sec:din}\\
$U_B,P$ & Unweighted unit field direction and $\grad_w\mathcal L$ & Lem.~\ref{lem:cancel}\\
$U$ & Error after constant rescaling of time & \eqref{eq:tame}\\
$I_T,I_+$ & Inner and outer radial bands & \eqref{eq:signs}\\
\bottomrule
\end{tabular*}\par
\endgroup

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup\small\raggedright

\endgroup

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}